%% file: cycles.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,tikz,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Kloosterman sums at ratios and three variables in arithmetic progressions},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}

\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\F}{\mathbb F}
\newcommand{\HH}{\mathcal H}
\newcommand{\PP}{\mathcal P}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\st}{\mathop{\sum}\nolimits^{*}}

\newcommand{\GG}{\mathbb G_m}
\newcommand{\AAa}{\mathcal A}

\newcommand{\FF}{\mathcal F}
\newcommand{\LL}{\mathcal L}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\FT}{\operatorname{FT}}

\newcommand{\Aaff}{\mathbb A}

\newcommand{\avg}{\mathop{\mathbb E}}

\newcommand{\bfx}{\mathbf x}
\newcommand{\bfw}{\mathbf w}
\newcommand{\bfv}{\mathbf v}

\newcommand{\ppdiv}{\mathrel{\|}}
\newcommand{\bfh}{\mathbf h}
\newcommand{\bfk}{\mathbf k}
\newcommand{\bfa}{\boldsymbol\alpha}

\newcommand{\bfz}{\mathbf z}
\newcommand{\bft}{\mathbf t}
\newcommand{\Klo}{\mathcal K}

\newcommand{\SSS}{\mathcal S}

\newcommand{\MM}{\mathcal M}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\CCo}{\mathbb C}

\newcommand{\gr}{\operatorname{gr}}
\newcommand{\core}{q_*}

\begin{document}
\begin{center}
{\LARGE\bfseries Kloosterman sums at ratios and three variables\\[3pt] in arithmetic progressions\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $X=ABY$ be the product of three lengths. We study
the distribution of $mny$ in reduced residue classes, with
smooth weights in $m,n$ and arbitrary coefficients of
Euclidean norm at most $\sqrt Y$ in $y$. For
$AB\ge X^{2/3+2\delta+\varepsilon}$ we obtain a power saving in
the sum of the largest discrepancies over all moduli
$q\le X^{1/2+\delta}$ for $0\le\delta\le0.00012$. Three equal
lengths are admissible if $q$ has a divisor with exponent
in a fixed compact subinterval of $(1/9,1/3)$ in base $q$.
Near exponent $5/17$ the condition on $AB$ becomes
$AB\ge X^{11/17+\varepsilon}$. The coefficients can depend
on the modulus and the class.

The underlying estimates save a power over the complete
operator norm bound for classical Kloosterman sums at
ratios. For squarefree moduli the two intervals may have
lengths up to $q^{2/3-\varepsilon}$, or $q^{12/17-\varepsilon}$
in the last divisor range. We retain an extra frequency
before taking a fourth or sixth moment. To bound the resulting
correlations we recover the parameters from inertia along
coordinate flags, using two different weights in the
invariants on a face.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.15em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\input{products}
\input{intervals}
\input{kernels}
\input{moment}
\input{absolute}
\input{moves}
\input{inverse}
\input{progressions}
\input{fourier}
\input{faces}
\input{paths}
\input{weights}
\input{planes}
\input{groups}
\input{tensors}
\input{flags}
\input{references}

\end{document}

%% file: products.tex
\section{Three factors of equal length}\label{sec:products}

Let $m,n,y$ each run through $[N,2N)$, put $X=N^3$ and
choose a reduced class $a$ modulo $q$. For each $y$ compare
the number of solutions of
\[
                        ymn\equiv a\pmod q
\]
with its average over the reduced classes. How large can
the \emph{sum over $y$ of the absolute discrepancies} be,
if $a$ is chosen to make this sum as large as possible?
A bound for the signed sum, however strong, can conceal
cancellation between different values of $y$.

Here is one consequence of our results. Suppose $q$ is
squarefree and has a divisor between $q^{0.215}$ and
$q^{0.300}$. For $q\le X^{0.50005}$ the sum of absolute
discrepancies is $O(X^{1-c}/q)$ for an absolute $c>0$.
In particular the error saves a power even past the square
root of $X$. The class may change with $q$ but is common
to all $y$ for a given $q$.

\subsect{Smooth weights and arbitrary coefficients}
For real $A,B,Y\ge1$ put $X=ABY$ and write $y\sim Y$ for
$Y\le y<2Y$. Take smooth $f,g$ supported in $[1,2]$ and
complex coefficients $\gamma_y$, with
\[
   \|f^{(i)}\|_\infty+\|g^{(i)}\|_\infty\le X^{o(1)}
       \quad(i\ge0\text{ fixed}),\qquad
   \sum_{y\sim Y}|\gamma_y|^2\le Y X^{o(1)} .
\]
They may be chosen after fixing $q,a$ with these bounds
uniform over the family. For $(a,q)=1$ let
\begin{align}
  d_{q,a}(y,m,n)&=\ind_{ymn\equiv a\bmod q}
                   -\frac{\ind_{(ymn,q)=1}}{\varphi(q)},\notag\\
  \mathcal D(q,a)&=\sum_{y\sim Y}\gamma_y
        \sum_{m,n\in\Z} f(m/A)g(n/B)d_{q,a}(y,m,n).
                                                   \label{eq:discrepancy}
\end{align}
In particular $\gamma_y$ can remove the sign of each inner
sum. For a family $\QQ$ of moduli the estimates of interest
are
\begin{align}
 \sum_{\substack{q\le X^{1/2+\delta}\\q\in\QQ}}
      \max_a^*|\mathcal D(q,a)|&\ll X^{1-c},\label{eq:avg}\\
 \max_a^*|\mathcal D(q,a)|&\ll X^{1-c}/q
        \quad(q\in\QQ,\ q\le X^{1/2+\delta}),\label{eq:individual}
\end{align}
where maxima are over the reduced classes. The individual
estimate will sometimes have an extra restriction on
\[
                \core=\prod_{p^\nu\ppdiv q,\ \nu\ge2}p^\nu .
\]
The case $q=1$ contributes zero and is omitted.

\begin{thm}\label{th:products}
Fix $\xi>0$. The savings $c>0$ may depend on the fixed
parameters.
\begin{enumerate}
\item Fix $0\le\delta\le0.00012$. If
\begin{equation}\label{eq:all}
                    AB\ge X^{2/3+2\delta+\xi},
\end{equation}
then \eqref{eq:avg} holds over all moduli. Also
\eqref{eq:individual} holds for $\core\le q^{0.249}$.
\item Fix $1/9<\rho_0<1/3$. There exist
$\delta,\beta,\kappa>0$ with the following property.
Let $\QQ$
consist of the $q$ having a divisor $d'$ with
$|\log_q d'-\rho_0|\le\kappa$. If
\begin{equation}\label{eq:w}
             AB\ge X^{w(\rho_0)+\xi},\qquad
 w(\rho_0)=\frac12\left(1+\max\left(\rho_0,
                         \frac{5-3\rho_0}{14}\right)\right),
\end{equation}
then \eqref{eq:avg} holds for this $\QQ$, and
\eqref{eq:individual} holds with the extra condition
$\core\le X^\beta$.
\end{enumerate}
Both statements allow $y\sim Y$ to be replaced by any
arithmetic progression of the same cardinality and step
coprime to $q$. The implicit constants and the starting
value of $X$ may depend on the uniform weight bounds.
\end{thm}

For a divisor with exponent in a fixed compact subinterval
of $(1/9,1/3)$ the second part allows $AB=X^{2/3}$,
by a finite cover. At $\rho_0=5/17$ the limiting threshold
for $AB$ is $X^{11/17}$. For instance one can take
$A=B=X^{0.325}$ and $Y=X^{0.35}$ for a sufficiently
small neighbourhood of this divisor exponent. At $\delta=10^{-4}$ the first part already gives the
unrestricted average for $AB\ge X^{0.6669}$. The following
choices specify both a divisor range and a level.

\begin{thm}\label{th:levels}
In each row, for $AB\ge X^w$, \eqref{eq:avg} holds with
the given $\delta$ and some absolute $c>0$. A divisor
range means that some $d'\mid q$ has $\log_q d'$ in that
range. The last column gives the extra condition for
\eqref{eq:individual}.
\[
\begin{array}{cccc}
\toprule
w &\delta &\text{Divisor range}&\text{Individual estimate}\\
\midrule
2/3&5\cdot10^{-5}&[0.215,0.300]&\core\le X^{11\delta/5}\\
2/3&10^{-5}&[0.160,0.326]&\core\le X^{11\delta/5}\\
0.655&10^{-5}&[0.265,0.295]&\core\le X^{11\delta/5}\\
\bottomrule
\end{array}
\]
\end{thm}

\begin{cor}\label{cor:sharp}
In Theorems~\ref{th:products} and \ref{th:levels} one may
replace $|\mathcal D(q,a)|$ by
\begin{equation}\label{eq:sharp}
       E_2(q,a)=\sqrt{Y\sum_{y\sim Y} E_y^2},\qquad
       E_y=\max_{\mathcal R}
                   \left|\sum_{(m,n)\in\mathcal R} d_{q,a}(y,m,n)\right|,
\end{equation}
possibly decreasing $c$. Here $\mathcal R$ is the set of
integer points in any rectangle in $[A,2A]\times[B,2B]$,
optionally restricted by $n\le F(m)$ with $F$ monotone
in either direction. All these choices are separate for
each $y$.
\end{cor}

This includes $ymn\le Z$ and gives the opening example by
Cauchy--Schwarz. The allowance for arbitrary $\gamma_y$
also lets one collect other factors into $y$ using a divisor
bound.

\subsect{What happens at the square root}
Two applications of Poisson summation in the opening example
at $q$ near $X^{1/2}$ give frequencies of size about
$X^{1/6}$ each. Their product has size about $X^{1/3}$.
Together with $y$ this gives two intervals of length about
$q^{2/3}$ in a Kloosterman sum at a ratio. The full matrix
bound costs about $\sqrt X$ for one modulus. At
$q=X^{1/2+\delta}$ the desired scale $X/q$ is smaller
by $X^\delta$. We need to save a power in the matrix
estimate even as the two intervals get a little longer.

The earlier bound \cite[Theorems 1.1 and 1.3, Corollaries
1.5 and 1.6]{Quo} treats the common length $q^{5/8-\eps}$
for every modulus, and $q^{2/3-\eps}$ for several factorizations.
It gives $AB\ge X^{11/16+\xi}$ for every modulus individually.
Here the first new step is to retain one more frequency
before using a trace moment. With a fourth moment this
pushes the common length to $q^{2/3-\eps}$ even for prime
moduli. A sixth moment, together with a divisor, crosses
$2/3$. The finite field question it raises is how often a
product of translated traces can have a main term. We
recognize the parameters using inertia at two successive
coordinate hyperplanes. A term of lower weight in this
calculation detects variation even when the sum of the
parameters is constant.

\subsect{Comparisons}
The product and ratio versions of bilinear Kloosterman
estimates differ in the supports after inversion. For two
intervals in a product see, for example,
\cite[Theorem 1.2]{KMS}, \cite[Theorem 1.1]{MQW},
\cite[Theorems 1.1 and 1.2]{Pas}
and \cite[Theorem 1.1]{BP}. An interval paired with the
inverses of another interval falls under estimates for
more general sets. For arbitrary sets see Xu and Zhang
\cite{XZ}. For a structured support or negative powers
see Xi \cite[Theorem 1.2]{Xi} and
Fouvry, Kowalski, Michel and Sawin
\cite[Theorem 1.3(2)]{FKMS}. To compare the latter at
a prime, with two lengths $p^\alpha$ its second term has
exponent
\[
             \alpha+\frac{3/4+7/(4l)-2\alpha}{2l}
\]
multiplying the product of Euclidean norms. At $\alpha=2/3$
this is above $1/2$ for every $l\ge2$, even before imposing
the length conditions. We use their stratification theorem
for a different set of complete sums.

For the progression problem, fixing $y$ and using the Weil
bound after completion requires a margin in $AB$ above
$q^{3/2}$, compare \cite[Lemma 6.4]{May}. The ternary
divisor problem admits strong results when all three
variables have suitable smooth weights, including
\cite[Theorem 1.1 and Section 5]{FKM3} at primes and
\cite[Proposition 5.4]{May} for factored moduli with a
further short coefficient. The choice of $\gamma_y$ in
\eqref{eq:discrepancy} calls for control of an absolute
value before summation over $y$.

The connection with Elliott--Halberstam \cite{EH} is through
convolutions in decompositions such as Heath-Brown's identity
\cite{HB}. The bounds do not give a new family of moduli for
the primes themselves. For example, with five free factors
of length near $X^{1/5}$, any two have product near $X^{2/5}$.
Combining two into a single smooth summation variable is
unjustified, since its coefficient counts factorizations
in prescribed intervals. Such configurations remain outside
the present argument.

%% file: intervals.tex
\section{Kloosterman matrices on two intervals}\label{sec:intervals}

For $q\ge2$ write $e_q(x)=\exp(2\pi i x/q)$ and
\[
 K_q(c)=q^{-1/2}\st_{w\bmod q}e_q(w+c/w).
\]
Stars on residue sums require units. Slashes in arguments
modulo $q$ denote multiplication by an inverse. For a unit
$a$ define
\begin{equation}\label{eq:matrices}
 A_q(x,y)=q^{-1/2}K_q(ax/y),\qquad
 D_{q,a}(x,y)=q^{-1/2}K_q(a/(xy)).
\end{equation}
The columns in both matrices are units. In $A_q$ the rows
are all residues and in $D_{q,a}$ they are units. Write
$P_I,P_J$ for coordinate projections, omitting nonunits
where required. The intervals may start anywhere and may
be arithmetic progressions with any invertible steps.
All norms are Euclidean operator norms with counting measure.
For example a bound $q^{-c}$ on $\norm{P_I A_q P_J}$ means
\[
  \left|\sum_{x\in I}\st_{y\in J}
              \alpha_x\beta_y K_q(ax/y)\right|
       \le q^{1/2-c}\norm{\alpha}_2\norm{\beta}_2 .
\]
The complete operator norms are at most one. For long
intervals the pointwise Weil bound need not improve on
this even in the prime case.

\begin{thm}\label{th:intervals}
Fix $\eps>0$.
\begin{enumerate}
\item For $\core\le q^{1/3-\eps}$ and
$|I|,|J|\le q^{2/3-\eps}$ one has
$\norm{P_I A_qP_J}\ll_\eps q^{-c}$ with $c=c(\eps)>0$.
For squarefree $q$ the bound also holds when
$|I|\le q^{4/5}$ and $|J|\le q^{33/50}$.
\item Fix $1/9<\rho_0<1/3$ and put
\[
 \theta_0=\max\left(\rho_0,\frac{5-3\rho_0}{14}\right).
\]
There are $c,\kappa>0$ depending only on $\rho_0,\eps$
such that if $\core\le q^{1/6}$ and $\core\mid d\mid q$
with $|\log_q d-\rho_0|\le\kappa$, then
\[
 |I|,|J|\le q^{1-\theta_0-\eps}
        \quad\Longrightarrow\quad
            \norm{P_I A_qP_J}\ll_{\rho_0,\eps}q^{-c}.
\]
\item Fix $0\le \rho_0<1/3$. For $\core\mid d\mid q$
with $|\log_q d-\rho_0|\le\kappa$, one has
\[
 |I|,|J|\le q^{(5+\rho_0)/8-\eps}
       \quad\Longrightarrow\quad
             \norm{P_I D_{q,a}P_J}\ll_{\rho_0,\eps}q^{-c}
\]
for some $c,\kappa>0$ depending only on $\rho_0,\eps$.
\end{enumerate}
\end{thm}

In particular the length exponent for ratios at a squarefree
modulus reaches $12/17$ in the limit at $\rho_0=5/17$.
Figure~\ref{fig:region} shows how the divisor enters. The
middle line segment with positive slope comes from volume,
and the descending one from fitting an auxiliary prime inside
the frequency interval.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=25cm,y=42cm]
 \draw[->] (0,.657) -- (0,.719);
 \draw[->] (0,.657) -- (.361,.657) node[right] {$\rho_0$};
 \draw[ink!40,dashed] (0,{12/17}) -- ({5/17},{12/17})
                       -- ({5/17},.657);
 \draw[ink!40,dashed] ({1/9},.657) -- ({1/9},{2/3});
 \draw[ink!40,dashed] ({1/3},.657) -- ({1/3},{2/3});
 \draw[ink!50] (0,{2/3}) -- ({1/3},{2/3});
 \draw[ink,very thick] (0,{2/3}) -- ({1/9},{2/3})
     -- ({5/17},{12/17}) -- ({1/3},{2/3});
 \fill[ink] ({5/17},{12/17}) circle (1.6pt);
 \foreach \x/\s in {0/0,0.111111/{1/9},0.2941176/{5/17},0.33333/{1/3}}
    \node[below] at (\x,.657) {$\scriptstyle\s$};
 \node[left] at (0,{2/3}) {$\scriptstyle 2/3$};
 \node[left] at (0,{12/17}) {$\scriptstyle 12/17$};
 \node[anchor=west,text=ink] at (.013,.691) {\small Length exponent};
\end{tikzpicture}
\caption{Limiting common exponent in Theorem~\ref{th:intervals}
for ratios at squarefree moduli with a divisor near $q^{\rho_0}$.
The estimates require a fixed margin below the graph.}
\label{fig:region}
\end{figure}

\subsect{Parameters for a quantitative bound}
For $r\in\{2,3\}$, let $u=r-1$, $D=2r-1$. Given $\core\mid d\mid q$
write $\lambda=\log_q\core$ and $\rho=\log_q d$.
For a positive integer $n$ and a real $\gamma>0$ set
\begin{equation}\label{eq:params}
  v=\frac{1-\rho}{2n},\qquad b=2Dn+2 .
\end{equation}
Given $s,t$ define
\begin{align}
  \Lambda&=\min\{2t-(1+\lambda)/2,\ (r+1)t-1\},\notag\\
  \Xi&=s+2rt-D/2+(D/2-1)\rho-4\gamma-v,\label{eq:Xi}\\
  \Delta&=\min\{\Lambda,\ \gamma,\
                 (t-\rho-5\gamma-v)/2,\ \Xi/b\}.\notag
\end{align}

\begin{thm}\label{th:exponents}
Suppose $s,t>0$, $0<\tau<\min(s,t)$ and
\begin{equation}\label{eq:positive}
     \Delta>0,\qquad
          \max(s,2t)+\rho+\tau+2\gamma<1.
\end{equation}
Then for $|I|\le q^{1-s}$ and $|J|\le q^{1-t}$,
\begin{equation}\label{eq:ratio}
    \norm{P_I A_q P_J}
      \ll q^{-\min(\tau/2,\Delta/(4r))+o(1)}.
\end{equation}
For $D_{q,a}$, put $s=\tau=0$ and assume $t>0$ and
\eqref{eq:positive}. Then for $|I|,|J|\le q^{1-t}$,
\begin{equation}\label{eq:inverse}
       \norm{P_I D_{q,a} P_J}\ll q^{-\Delta/(2r)+o(1)}.
\end{equation}
The bounds are uniform for fixed choices of the parameters
other than $\rho,\lambda$, with fixed margins in the strict
inequalities. Throughout, $q^{o(1)}$ permits a loss
$O_\eta(q^\eta)$ for each fixed $\eta>0$.
\end{thm}

We will prove \eqref{eq:ratio} in
Sections~\ref{sec:kernels}--\ref{sec:moves} using the finite
field estimates of Proposition~\ref{prop:finite}. The inverse
product case and the choices of parameters follow in
Section~\ref{sec:inverse}.

%% file: kernels.tex
\section{Keeping the frequency of the first interval}\label{sec:kernels}

We explain the argument first at a prime $p$. A direct fourth
moment for $A_p$ would give four frequencies. We introduce
one frequency in the row variable, take an operator norm
\emph{for each value of that frequency}, and only then
take the fourth or sixth moment.

\subsect{A positive majorant}
With $e(z)=\exp(2\pi i z)$, for an integer $F\ge1$ put
\[
 W_F(z)=\left|F^{-1}\sum_{a=1}^F e(az)\right|^2
       =\sum_j w_F(j)e(jz),\qquad
 w_F(j)=F^{-1}(1-|j|/F)_+.
\]
On a residue interval of length at most $q/(3F)$, with $F=o(q)$,
$W_F((x-x_0)/q)$ is bounded below by an absolute positive
constant for an integer $x_0$ nearest the centre. This follows
from the sine formula. In the following calculation take
both steps to be one. Unit steps are absorbed into the
Kloosterman parameter by scaling the two variables.

Let $B_{q,j}=A_q^*\operatorname{diag}(e_q(jx)) A_q$. It is a
contraction, as is $A_q$. Indeed the matrix
$q^{-1}\st_w e_q(xw+y/w)$ on all residues is a product
of two unitary additive Fourier matrices with a partial
permutation in between, sending units to their inverses.
For $y$ a unit this matrix has entries $q^{-1/2}K_q(xy)$.
Changing variables and restricting gives both $A_q$ and
the inverse product matrix.
Majorizing the projection on $I$ in the squared norm gives
\begin{equation}\label{eq:first}
 \norm{P_I A_q P_J}^2\ll
   F^{-1}+ F^{-1}\sum_{0<|j|<F}\norm{P_J B_{q,j}P_J}.
\end{equation}
For $p\nmid j$ the exact identity at a prime is
\begin{equation}\label{eq:bj}
 B_{p,j}(y,z)=
  e_p(-a/(jy))\,D_{a^2/j^2}(y,z)\,e_p(-a/(jz))-p^{-1},
 \qquad D_b(y,z)=p^{-1/2}K_p(b/(yz)).
\end{equation}
Indeed, use the Fourier expansion
$A_p(x,y)=p^{-1}\st_w e_p(wx+a/(wy))$, valid also at zero.
By reality we may put the conjugate on the second factor.
Summation over $x$ gives
\[
    p^{-1}\sum_{w\ne0,-j}e_p\left(\frac a{wy}-\frac a{(w+j)z}\right).
\]
Put $v=(w+j)/w$. Removing $v=1$ after completing the sum
gives \eqref{eq:bj}. This is the correlation in
\cite[(4.4) and proof of Lemma A.8]{KSWX}, see also
\cite[Lemma 2.1]{Bian} and \cite[Section 3]{Quo}.
Removing two unitary diagonal factors and using H\"older
now gives for $F<p$
\begin{equation}\label{eq:prime}
 \norm{P_I A_p P_J}^2\ll F^{-1}+\frac{|J|}p+
 \left(\frac1F\sum_{0<|j|<F}
   \norm{P_J D_{a^2/j^2}P_J}^{2r}\right)^{1/(2r)}.
\end{equation}
The two diagonal factors are gone, but the parameter $j$
is still present inside the Kloosterman sum.

\subsect{The cycle}
For a matrix $M$ on the units modulo $q$ define
\begin{equation}\label{eq:cycle}
 U_q(M;\bfh,\bfk)=\st_{\bfx,\mathbf y\bmod q}
   e_q(\bfh\cdot\bfx+\bfk\cdot\mathbf y)
   \prod_{i=1}^r M(x_i,y_i)\overline{M(x_i,y_{i+1})},
 \qquad y_{r+1}=y_1 .
\end{equation}
If $M$ is a contraction, $|U_q|\le q$ by writing a trace
of a product of contractions. For intervals of centres
$x_0,y_0$ and lengths at most $q/(3H)$ with $H=o(q)$, let
$C$ be $M$ multiplied on the left and right by square roots
of the corresponding translated weights $W_H$. Then
\begin{align}
 \norm{P_I M P_J}^{2r}
  &\ll \tr((C^*C)^r)\notag\\
  &=\sum_{\bfh,\bfk}\prod_{i=1}^r w_H(h_i)w_H(k_i)
       e_q\left(-\sum_i(x_0 h_i+y_0 k_i)\right)
             U_q(M;\bfh,\bfk).\label{eq:triangle}
\end{align}
The first inequality uses the lower bounds for the weights
and the largest singular value of $C$. The equality follows
by expanding the trace, reading the cycle in either direction.

For a finite field of cardinal $P$, let $\psi$ be a nontrivial
additive character and define $K,D_b$ as in \eqref{eq:bj}
using $P,\psi$ in place of $p,e_p$ in the sums and normalization.
Write
\[
       T_{2r}(\bfh;\bfk)=U_P(D_1;\bfh,\bfk)
\]
with sums over nonzero field elements in \eqref{eq:cycle}.
We use the same subscript for field notation when the
field is specified. These traces are real by negating all
variables. For $b,\xi\ne0$ changing scales gives
\begin{equation}\label{eq:torus}
 U_P(D_b;\bfh,\bfk)=T_{2r}(\bfh/\xi;b\xi\bfk).
\end{equation}
For instance, on taking $b=a^2/j^2$ in the case $r=2$, we
have five integer variables $(j,h_1,h_2,k_1,k_2)$, whereas the
right hand side needs just three field parameters if $\xi$
is a linear form in $\bfh$.

\subsect{The two local estimates}
For $r=2,3$ set $u=r-1$, $D=2r-1$. Given $\bfa$ with
$\alpha_1\ne0$, parametrize the hyperplane
$\bfa\cdot\bfh=1$ by
\begin{equation}\label{eq:plane}
 \pi_{\bfa}(\bfz)=\left(\frac{1-\sum_{i=1}^{u}\alpha_{i+1}z_i}
                                  {\alpha_1},z_1,\ldots,z_u\right).
\end{equation}
Directions $\bfa$ will vary in the analytic argument. All
closed sets in the following proposition have bounded total
degree, independently of the field and the direction.
We use characters extended by trace over finite extensions.

\begin{prop}\label{prop:finite}
In sufficiently large characteristic the following statements
hold over the given field and all its finite extensions.
\begin{enumerate}
\item In $\Aaff^{2r}$ we have $|T_{2r}|\ll1$ outside a closed
set of codimension at least two, and $|T_{2r}|\ll P^{1/2}$
outside a closed set of codimension at least $r+1$.
Everywhere $|T_{2r}|\le P$.
\item Outside a proper closed set of $\bfa$ we have
$\prod_i\alpha_i\ne0$ and a dense open
$\Omega_{\bfa}\subset\{(\bfz,\bft)\in\Aaff^D:\bft\ne0\}$
with complement of bounded degree in $\Aaff^D$. The real function
\begin{equation}\label{eq:localL}
      L(\bfz,\bft)=\ind_{\Omega_{\bfa}}(\bfz,\bft)
                         T_{2r}(\pi_{\bfa}(\bfz);\bft)
\end{equation}
is bounded. For each integer $n\ge1$, outside
$O_n(P^{nD})$ tuples of $2n$ parameters
$(\bfz_i,\bft_i)$ in the full $D$-dimensional space,
\begin{equation}\label{eq:corr}
 \left|\sum_{\bfv}\psi(\bfw\cdot\bfv)
          \prod_{i=1}^{2n} L(\bfz_i+\bfv,\bft_i)\right|
                     \ll_n P^{u-1/2}
                    \quad\text{for all }\bfw .
\end{equation}
The sum runs over the full $u$-dimensional space. The open is
defined over the initial field, and $L$ is the trace function
of a complex of bounded complexity mixed of integral weights.
\end{enumerate}
\end{prop}

Sections~\ref{sec:fourier}--\ref{sec:flags} give the proof.
The first assertion will control the cost of excluding rare
frequency tuples. The second will give cancellation on the
remainder. The uniformity in $\bfw$ lets us keep the phases
of the majorants in \eqref{eq:triangle}.

%% file: moment.tex
\section{A moment with arbitrary linear phases}\label{sec:moment}

We pass from \eqref{eq:corr} to short sums in $u$ variables.
The two displacements for $r=3$ will use a common denominator.
We need the bound with a maximum over phases for each
parameter separately.

\begin{lem}\label{lem:box}
Let $m$ be squarefree and $0\le\kappa\le1$. For each $p\mid m$
take a closed set in $\Aaff^j_{\overline{\F}_p}$ of bounded
degree and codimension at least $c_p$. In a product of integer
intervals, each containing at least $m^\kappa$ integers, the
proportion of points satisfying all these local conditions
is at most
\[
                       m^{o(1)}\prod_{p\mid m}p^{-\kappa c_p}.
\]
The bound is uniform in $\kappa$ for fixed $j$ and degree bound.
\end{lem}

\begin{proof}
We recall the argument of \cite[Lemma 7.1]{Quo}. For each prime cover the given
set by boundedly many pieces on each of which at least
$c_p$ coordinates have boundedly many choices given the
preceding coordinates, in the same order at every prime.
Indeed, for an irreducible component of dimension $e$ project
away the last coordinate. If the projection has dimension
$e-1$, induction on the closure already gives $j-e$
constraints. Otherwise choose $e$ algebraically independent
coordinates of the projection. Together with the last
coordinate they give a hypersurface of bounded degree by
linear projection. Its equation involves the last coordinate.
Where the leading coefficient is nonzero this gives one
constraint in addition to $j-1-e$ from the projection.
On its zero set in the projection closure the dimension drops,
so induction gives the full number there too, with degree
bounded by Bézout. The zero dimensional and full space
cases are immediate.

After choosing pieces, let $m_i$ be the product of primes
constraining coordinate $i$ and $V_i$ the number of integers
in its interval. The Chinese remainder theorem bounds the
number of choices by $m^{o(1)}(1+V_i/m_i)$. Use
$\min(V_i,m_i)\ge m_i^\kappa$, multiply, and note that
all choices of pieces cost only $O(1)^{\omega(m)}=m^{o(1)}$.
\end{proof}

For $m$ squarefree take functions $L_p$ from
Proposition~\ref{prop:finite} at all $p\mid m$, with the
direction allowed to vary. Choose arbitrary nonzero
$a_p\bmod p$. For $x=(\bfz,\bft)\bmod m$ and an integer $V$
put
\begin{equation}\label{eq:R}
 R(x)= V^{-u}\sup_{\bfw\in\R^u}
      \left|\sum_{\bfv\in[1,V]^u}e(\bfw\cdot\bfv)
            \prod_{p\mid m}L_p(\bfz+a_p\bfv,\bft)\right|.
\end{equation}

\begin{prop}\label{prop:moment}
For $n\ge1$ integral, $b=2Dn+2$, and $V\ge m^{1/(2n)}$,
\begin{equation}\label{eq:short}
             \sum_{x\bmod m} R(x)^b
                         \ll_n (2mV)^{o(1)}m^{D/2}.
\end{equation}
\end{prop}

\begin{proof}
Use first one finite field with a nonzero step $a$ and set
\[
 \Sigma(\bfv_1,\ldots,\bfv_b)=
       \sum_{\bfz,\bft}\prod_{i=1}^{b} L(\bfz+a\bfv_i,\bft),
 \qquad
   \sum_{i\le b/2}\bfv_i=\sum_{i>b/2}\bfv_i.
\]
Eliminate the last vector. The resulting space has dimension
$e_0=u(b-1)$. The function is the trace of a bounded
complexity complex mixed of integral weights by tensor
product, affine pullbacks and compactly supported direct
image. To sum $|\Sigma|^{2n}$ over this space, expand in the
$2n$ parameters $x_j=(\bfz_j,\bft_j)$ and exchange the two
lists. For each such tuple the sum over the displacements is
\[
      P^{-u}\sum_{\bfw}|\widehat C(\bfw)|^b,\qquad
      C(\bfv)=\prod_{j=1}^{2n} L(\bfz_j+a\bfv,\bft_j),
\]
where the Fourier transform is unnormalized. We used reality
and additive orthogonality. By Parseval this is
$\ll_n P^u\max_{\bfw}|\widehat C(\bfw)|^{b-2}$.
Using \eqref{eq:corr} and the trivial bound for the
exceptional tuples gives
\begin{equation}\label{eq:exchange}
  \sum |\Sigma|^{2n}
     \ll_n P^{2nD+u+(u-1/2)(b-2)}+P^{nD+e_0}
     \ll_n P^{nD+e_0}.
\end{equation}
This holds over all extensions. By the stratification
theorem of Fouvry, Kowalski, Michel and Sawin
\cite[Theorem 2.4]{FKMS}, with moment parameter $n$ and
exponent $nD+e_0$, the cost $O_n(P^{(D+i)/2})$ for
$0\le i\le D$ can be used on strata of codimension at
least $ni$ and bounded degree of their closures. Explicitly
the bound for $i$ holds outside the next closed set of
codimension at least $n(i+1)$, and for $i=D$ it holds
everywhere by boundedness.

Return to $m$ and the box of displacements, imposing the
displayed relation over the integers. Applying Lemma~\ref{lem:box}
on the free coordinates with $\kappa=1/(2n)$, dropping
the box condition on the last vector, gives
\begin{equation}\label{eq:abscomplete}
     \sum_{\text{related lists in the box}}
                  \left|\prod_{p\mid m}\Sigma_p\right|
                   \ll_n m^{D/2+o(1)} V^{e_0}.
\end{equation}
Indeed each $p^{i/2}$ is paid for by $p^{-\kappa ni}$,
and there are $m^{o(1)}$ choices of strata.

Finally write $Q_x(\bfw)$ for the sum in \eqref{eq:R}.
The power $Q_x^{b/2}$ has $O_n(V^u)$ frequencies. Cauchy
and Parseval give
\[
  \sup_{\bfw}|Q_x(\bfw)|^b
            \ll_n V^u\int_{[0,1]^u}|Q_x(\bfw)|^b\dd\bfw .
\]
Expanding, integration imposes exactly the relation on the
list of displacements. Sum over $x$ before taking absolute
values. The resulting coefficient factors by the Chinese
remainder theorem, so \eqref{eq:abscomplete} applies.
Dividing by $V^{ub}$ proves \eqref{eq:short}, since
$u+e_0=ub$.
\end{proof}

%% file: absolute.tex
\section{Separating the large local factors}\label{sec:absolute}

We return to a general modulus $q$ and the parameters of
Theorem~\ref{th:exponents}. Write $B_0=\core$ for its powerful
part. The sum in \eqref{eq:first} reduces to moments at
divisors $q'$ of $q$ with
\[
             B_0\mid q',\qquad q'\ge q^{1-\tau}.
\]
We retain the factor on $B_0$ in the calculation. Dropping
it by contraction at this point would shorten the available
frequency intervals.

\subsect{The reduction}
Set $F=\lfloor q^s/10\rfloor$ and $H=\lfloor q^t/10\rfloor$,
with $q$ sufficiently large. At a factor $l$ coprime to its
cofactor, the Chinese remainder theorem changes $a$ to
$a/(q/l)^2$ and $j$ to $j/(q/l)$ in $B_{q,j}$, in the ring
modulo $l$. Set $g=(j,q/B_0)$ and
expand \eqref{eq:bj} at all $p\mid q/(gB_0)$. Write $l$
for the product of primes where the constant term is taken,
and $q'=q/(gl)$. Denote by $J'$ the image of $J$ modulo
$q'$. For each pair $g,l$ the contribution to the projected
norm at a given $j$ is at most
\begin{equation}\label{eq:const}
            \left(\frac1l+\frac{|J|}q\right)
                    \norm{P_{J'} M_{j'} P_{J'}},
          \qquad j=gj',
\end{equation}
where after removing unitary diagonal factors we have
\[
  M_{j'}=B_{B_0,cj'}\otimes
              \bigotimes_{p\mid q'/B_0}D_{b_p/(j')^2}.
\]
All $c,b_p$ and the parameter of $A_{B_0}$ are fixed local
units. A factor at modulus one is always interpreted as $1$.
Indeed the constant factors act via the vector
$l^{-1/2}\ind$ on the units modulo $l$. In each class
modulo $q/l$ there are at most $1+|J|l/q$ lifts in $J$.
Cauchy gives the square root of the prefactor on each side.
After summing over these lifts the vector is still supported
above $J'$ modulo $q'$. We may enlarge the support to this
whole inverse image and use contraction on the $g$ factor.
This proves \eqref{eq:const}. The replacement of $j$ by
$gj'$ only changes fixed units since $(g,q')=1$.

The proportion of frequencies with a given $g$ is $O(1/g)$.
Thus terms with $gl>q^\tau$ cost $q^{-\tau+o(1)}$ in
\eqref{eq:first}, using $t>\tau$ and the divisor bound.
Otherwise the prefactor in \eqref{eq:const} is $O(1/l)$.
Put $F'=F/g$, which grows by a fixed power of $q$, and
partition $J'$ into $O(gl)$ intervals of length at most
$q'/(3H)$. This is possible since $|J|H\le q/10$.
For any two of these intervals $J_1,J_2$ we will show
\begin{equation}\label{eq:need}
  \frac1{F'}\sum_{\substack{0<|j'|<F'\\(j',q'/B_0)=1}}
          \norm{P_{J_1} M_{j'} P_{J_2}}^{2r}
                   \ll q^{-\Delta+o(1)} .
\end{equation}
Here we may drop any further restrictions on $j'$ from
the factorization, by positivity of the norm powers
\emph{before} expanding the trace.

To see sufficiency, the squared norm on $J'$ is bounded by
the sum of the squared block norms, by Cauchy applied to
the norms of the components of a vector. Average this
inequality, using H\"older on each block in \eqref{eq:need},
and take a square root. The first moment on $J'$ normalized
by $F'$ is then $\ll gl\,q^{-\Delta/(2r)+o(1)}$. In
\eqref{eq:first} the factor $gl$ is cancelled by $F'/F=1/g$
and the $O(1/l)$ of \eqref{eq:const}. Thus
\[
   \norm{P_I A_q P_J}^2\ll
       q^{-s}+q^{-\tau+o(1)}+q^{-\Delta/(2r)+o(1)} ,
\]
as required. In particular removal of the local factors
has not shortened the admissible length of $J$.

For the proof of \eqref{eq:need} rename $j'$ as $j$.
Apply \eqref{eq:triangle} with the two block centres.
For a local factor $a_0$, either $B_0$ or a prime dividing
$q'/B_0$, the local characters of $\bfh,\bfk$ use
$\lambda_{a_0}=(q'/a_0)^{-1}\bmod a_0$. By
\eqref{eq:torus} the trace
factorizes as
\begin{equation}\label{eq:product}
 Z(j,\bfh,\bfk)=
 U_{B_0}(B_{B_0,cj};\lambda_{B_0}\bfh,\lambda_{B_0}\bfk)
   \prod_{p\mid q'/B_0}T_{2r}(\bfh;b'_p\bfk/j^2),\qquad
             b'_p=b_p\lambda_p^2 .
\end{equation}
Henceforth the sum is normalized by $F' H^{2r}$ and the
triangular weights have height one. We will take absolute
values for some exceptional sets, retaining the phases for
the main sum.

\subsect{The powerful part}
For any contraction $M$ on the units modulo $l$,
\begin{equation}\label{eq:pathbound}
   l^{-2r}\sum_{\bfh,\bfk\bmod l}|U_l(M;\bfh,\bfk)|^2
                         \le l\max_{x,y}|M(x,y)|^2.
\end{equation}
By Parseval the left hand side is the sum of the products of
squared absolute entries. Remove one edge by its maximum.
Summing at the ends of the remaining path costs at most one
per vertex by the row and column norm bounds, until just one
vertex of size at most $l$ remains.

\begin{lem}\label{lem:entry}
For any $l\ge2$,
\[
           \max_{y,z}|B_{l,j}(y,z)|
                     \ll l^{o(1)}\sqrt{(j,l)/l}.
\]
\end{lem}
\begin{proof}
It suffices by factorization to prove this with an absolute
constant at $l=p^\nu$. Put $c_1=a/y,c_2=a/z$ locally.
The calculation of \eqref{eq:bj} before the last substitution,
with $u=1/w$, gives
\[
 B_{l,j}(y,z)=\frac1l\sum_{p\nmid u(1+ju)}
       e_l\left(c_1u-c_2\frac{u}{1+ju}\right),
\]
with $u$ taken modulo $l$. If $l\mid j$ use contraction.
Otherwise let $j=p^b j_0$ with $p\nmid j_0$ and $m=\nu-b$.
Summing over shifts by multiples of $p^m$ forces
$p^b\mid c_1-c_2$. The remaining normalized sum modulo $p^m$
has phase
\[
 Q(u)=\frac{c_1-c_2}{p^b}u+c_2j_0\frac{u^2}{1+ju},
               \qquad Q''(u)=2c_2j_0(1+ju)^{-3}.
\]
For $m=1$ it is a quadratic Gauss sum if $b>0$, or a
Kloosterman sum by $v=1+ju$ if $b=0$, up to a missing
term and a constant phase. This gives $O(p^{-1/2})$ by
the classical bounds, with the trivial estimate at $2$.

For $m\ge2$ the number of roots of $Q'$ modulo $p^i$ on the
domain is bounded absolutely for $i\ge1$. At an odd prime
the numerator is at most quadratic with simple roots on
the domain, which lift uniquely. At $2$ the domain is empty
for odd $j$. For even $j$ and distinct $u,u'$ congruent
modulo $4$,
\[
 Q'(u)-Q'(u')=c_2j_0
    \frac{(u-u')(2+j(u+u'))}{(1+ju)^2(1+ju')^2}
\]
has valuation $1+v_2(u-u')$. This suffices for the bound.
Write $m=2i$ or $2i+1$. Sum over the top $i$ digits, forcing
a root modulo $p^i$. For odd $m$ the middle digit gives a
quadratic sum with unit quadratic coefficient $Q''/2$, of
size $\sqrt p$ for odd $p$ and at most two at $2$. Taylor
expansion here follows by a geometric series at the unit
denominator. In either case the normalized sum is
$O(p^{-m/2})$.
\end{proof}

\subsect{Absolute moments in a box}
Let $\avg$ denote summation divided by $F' H^{2r}$, with the
$j$ of \eqref{eq:need} and $|\bfh|_\infty,|\bfk|_\infty\le 2H$.
For any subproduct of \eqref{eq:product} containing the
$B_0$ factor, one can split its absolute value as $Z_1+Z_2$
with
\begin{equation}\label{eq:Z}
             \avg Z_1^2\ll q^{o(1)},\qquad
             \avg Z_2\ll q^{-\min(\Lambda,(t-\lambda)/2)+o(1)}.
\end{equation}
If the subproduct modulus is at most $H$, one may take
$Z_2=0$. The estimates allow arbitrary further restrictions
by indicators.

To verify this, for fixed $j$ sort the primes according to
the three bounds of Proposition~\ref{prop:finite}. Write
$W_2,W_{r+1}$ for the products at the costs $\sqrt p,p$,
respectively, and $W=W_2 W_{r+1}$. These require conditions
of codimension at least $2,r+1$. Boundedly many small primes
are absorbed in constants. All choices of products and
all constants per prime cost $q^{o(1)}$ in total.
\begin{itemize}
\item For $B_0 W\le H$ use the second moment. Each box
coordinate is dominated after normalization by a constant
times the complete measure modulo $B_0 W$. By
\eqref{eq:pathbound} and Lemma~\ref{lem:entry} the cost is
\[
      \ll q^{o(1)}(j,B_0) W_2^{-1}W_{r+1}^{1-r}.
\]
The mean of $(j,B_0)$ is $q^{o(1)}$, by summing divisors
and using $j\ne0$. This gives $Z_1$.
\item For $H/B_0<W\le H$ the two moduli need not fit in
the box together. Take second moments separately. The one
for $B_0$ is $\ll q^{o(1)}$, since $B_0\le d<H$.
For the remaining product on the indicated strata it is
$\ll q^{o(1)} W_2^{-1}W_{r+1}^{1-r}$ by complete residues
modulo $W$ alone. Thus the first moment of the product is
\[
     \ll q^{o(1)}W^{-1/2}
          \ll q^{o(1)}(B_0/H)^{1/2}
\]
by Cauchy. The saving $(t-\lambda)/2$ is larger than
$(t-\rho-5\gamma-v)/2$ already required in $\Delta$.
\item For $W>H$ use Lemma~\ref{lem:box} at $W$ with
$\kappa=\log_W H$. Since $B_0 W\le q$, the first moment costs
\[
 \ll q^{o(1)}B_0\max\left(\frac{W^{1/2}}{H^2},
                              \frac{W}{H^{r+1}}\right)
   \ll q^{o(1)}\max(q^{(1+\lambda)/2-2t},q^{1-(r+1)t}).
\]
\end{itemize}
The last two ranges give $Z_2$ as asserted. This calculation
explains the term $(r+1)t-1$ in $\Lambda$. In the fourth
moment it already requires $t>1/3$, irrespective of the
number of frequencies available for cancellation.

%% file: moves.tex
\section{Translating while preserving one linear form}\label{sec:moves}

We now prove cancellation in the weighted sum of \eqref{eq:product}.
Dividing $\bfh$ by a linear form in \eqref{eq:torus} puts the
variables on a fixed plane. To translate on that plane by a
small step we will arrange that the form is divisible by a
suitable prime. One prime will suffice for all $u$ coordinates.

Let $d_0=(d,q')$. Then $B_0\mid d_0$, $q'/d_0\le q/d$.
With the exponents of Theorem~\ref{th:exponents} use
\begin{equation}\label{eq:CV}
 C=\lceil q^\gamma\rceil,\quad V=\lceil q^v\rceil,\quad
 R_0=\lceil100d_0 q^{2\gamma}C^2 V\rceil .
\end{equation}
Thus $4C^2<R_0$ and $C R_0/H$ is small by a fixed power.
Take primes $P\in(R_0,2R_0]$ not dividing $q$ and
choose a set of $\asymp C^r$ primitive vectors
$\bfa\in[1,C]^r$. We will specify the set shortly. Put
\[
  \xi=\bfa\cdot\bfh,\quad
  N(\bfh)=\#\{(\bfa,P):P\mid\xi,\ \xi\ne0\},\qquad
  M_0=\sum_{\bfa,P}\frac1P.
\]

\begin{lem}\label{lem:choices}
We have $M_0\asymp C^r/\log q$ and $N(\bfh)/M_0\ll\log q$
on the enlarged box. With the uniform probability measure
on $[-H,H]^r$,
\begin{equation}\label{eq:variance}
  \avg_{\bfh}|N(\bfh)/M_0-1|^2
               \ll q^{o(1)}(C^{-2}+C R_0/H).
\end{equation}
\end{lem}
\begin{proof}
The first assertions follow by coprimality, the prime number
theorem and the bounded number of primes in the indicated
range dividing a nonzero integer of size at most $6CH$.
Each event in $N$ has probability $1/P+O(1/H)$ by solving
in one coordinate, including the cost of excluding $\xi=0$.

For distinct primitive forms select a nonsingular two-column
minor. Hold the other coordinates fixed. The two congruences
at $P,P'$ define a translate of a planar lattice of determinant
$PP'$, by the Chinese remainder theorem or, when $P=P'$,
by the minor being nonzero modulo $P$. The shortest nonzero
length is $\gg R_0/C$, since at least one of the two linear
forms in those coordinates must be nonzero on such a vector.
A translate of a lattice of determinant $D_0$ and shortest
length $\ell$ has $S^2/D_0+O(1+S/\ell)$ points in a half-open
square of side $S$. Indeed count on lines parallel to a
shortest vector with spacing $D_0/\ell$. Rounding costs
$O(1+S\ell/D_0)$, and comparing section lengths with the
area integral costs $O(S/\ell)$ by their total variation.
Use $\ell^2\ll D_0$. With $S=2H+1$ this gives the joint
probability bound $(1+O(C R_0/H))/(PP')$.

For the same form and distinct primes, count the nonzero
multiples of $PP'$ of size at most $rCH$. For $r=3$ each
value of the form has $O(H^2)$ preimages, giving probability
$O(C/(PP'))$. For $r=2$, with $A=\max\alpha_i$, there are
$O(AH/(PP'))$ multiples in range and $O(H/A)$ solutions
per multiple by primitivity and spacing on a line. The
probability is $O(1/(PP'))$. These contributions divided
by $M_0^2$ are both $O(C^{-2})$. Identical pairs cost the
first moment. This proves \eqref{eq:variance}, extending
the two-variable argument of \cite[Lemma 13.1]{Quo}.
\end{proof}

\subsect{Which prime factors to keep fixed}
Work outside $d_0$, thus only on squarefree factors of $q'$.
Fix an arbitrarily small $0<\eta<\gamma$. First mark
primes too small for Proposition~\ref{prop:finite}
or at which $\bfa$ is outside its good open, including
$\prod_i\alpha_i=0$. Choose the set in Lemma~\ref{lem:choices}
by keeping primitive forms for which this product of marked
primes is at most $q^\eta$. Only $o(C^r)$ forms are excluded
from the primitive ones. In fact the small primes have
bounded product. For any prescribed remaining product $W'$
of bad primes, Lemma~\ref{lem:box} applied at $W'$ to the
$C$-box with $\kappa=\min(1,\log_{W'} C)$ bounds its
proportion by $q^{o(1)}/\min(W',C)$ for $W'>1$.
Sum over the $q^{o(1)}$ divisors with $W'\gg q^\eta$.
This leaves $\asymp C^r$ forms by the elementary count
of primitive vectors.

Now insert $N/M_0$ in the weighted sum after \eqref{eq:product}.
By Cauchy on $Z_1$ in \eqref{eq:Z} and the uniform bound
on $N/M_0$ for $Z_2$, the error is at most
\begin{equation}\label{eq:insert}
          q^{o(1)}\left(C^{-1}+(C R_0/H)^{1/2}
                        +q^{-\min(\Lambda,(t-\lambda)/2)}\right).
\end{equation}

At the other primes mark $\xi=0$ and, for $\xi\ne0$, the
complement of $\Omega_{\bfa}$ at the parameters
\begin{equation}\label{eq:map}
           z_i=h_{i+1}/\xi\quad(1\le i\le u),\qquad
                 \bft=b'_p \xi\bfk/j^2 .
\end{equation}
These are exactly the parameters of \eqref{eq:torus}.
For fixed allowed $j$ the map is dominant since
$\alpha_1\ne0$ and $b'_p$ is a unit. The conditions thus
lie in a proper closed set of bounded degree in the
$2r$ frequencies. Remove points where the second product
of marked primes exceeds $q^{2\gamma-\eta}$. The same box
argument with $H$ in place of $C$, using $2\gamma<t$,
bounds their proportion for each form by
$q^{-2\gamma+\eta+o(1)}$. This removal costs
\begin{equation}\label{eq:marks}
        \ll q^{o(1)}(q^{-\gamma+\eta/2}
                           +q^{-\min(\Lambda,(t-\lambda)/2)}).
\end{equation}
Indeed, for each form and point there are boundedly many
possible primes $P$ dividing $\xi\ne0$, so after normalization
the measure is dominated by the uniform measure on forms
and the enlarged box up to $q^{o(1)}$. Use \eqref{eq:Z}
and Cauchy for $Z_1$. Denote the product of \emph{all}
marked primes left at a point by $E_0\le q^{2\gamma}$ and put
\[
              \ell_0=d_0 E_0,\qquad m=q'/\ell_0 .
\]
When summing for a prescribed $E_0$, attach the marking
indicators at its primes to the factor of modulus $\ell_0$.
At every $p\mid m$ use $L_p$ from \eqref{eq:localL},
setting it to zero also when $\xi=0$ modulo $p$.
This enforces exactly the unmarked conditions there.
The first product is fixed by the direction, so the two
size restrictions can be imposed from the direction and
$E_0$ alone.

\subsect{The displacements}
For each form, prime $P$, and choice of $E_0$, average the
changes of variables
\begin{equation}\label{eq:move}
 \bfh\longmapsto\bfh+\ell_0\frac{\xi}{P}
       \left(-\sum_{i=1}^{u}\alpha_{i+1}v_i,
                         \alpha_1 v_1,\ldots,\alpha_1 v_u\right),
       \qquad 1\le v_i\le V .
\end{equation}
These are bijections of the integer lattice $P\mid\xi$
preserving $\xi$, with inverse given by the negative
displacement. The conditions $\xi\ne0$ over the integers
and $(\xi,m)=1$ are unchanged. The factors at $\ell_0$, with
their indicators, are unchanged as well. If a translated
vector is in the original box, the original vector is in
$[-2H,2H]^r$, by \eqref{eq:CV} applied to the inverse map.
In \eqref{eq:map} the vector $\bft$ stays fixed, and $\bfz$
changes by $a_p\bfv$ with the common nonzero step
$a_p=\ell_0\alpha_1/P$ modulo $p$.

The character from the centres in \eqref{eq:triangle} has
affine phase in $\bfv$. For the triangular weights use
\[
    (1-|x|)_+=\int_{\R}
         \left(\frac{\sin\pi t}{\pi t}\right)^2 e(tx)\dd t .
\]
The density is nonnegative of integral one. Each argument
is affine in $\bfv$, even for the first coordinate in
\eqref{eq:move}. Thus after averaging and taking absolute
values we may use the maximum in \eqref{eq:R} without a
weight loss. In particular we need no estimate on mixed
derivatives of the weight.

\subsect{Multiplicity and volume}
For fixed $E_0$ use counting measure on the enlarged box,
$j$, forms and primes with the incidence condition, divided
by $F' H^{2r}M_0$. Its mass is $\ll q^{o(1)}$. The absolute
value of the fixed factor on $\ell_0$ has second moment
$\ll q^{o(1)}$ in this measure by \eqref{eq:Z}, since
$\ell_0\le d_0 q^{2\gamma}<H$. For this estimate one may drop
all marking indicators and use the bounded number of possible
$P$ at a point. Also $R(x)\ll q^{o(1)}$ everywhere.
The vector $\bfh$ is nonzero since $\xi\ne0$, and we
can ignore $\bfk=0$ since $\bft$ is unchanged by displacement
and the local functions vanish there. Group the two gcds
of the coordinates of $\bfh,\bfk$ into dyadic ranges
$[U_1,2U_1),[U_2,2U_2)$. The mass in this part is
$\ll q^{o(1)}(U_1U_2)^{1-r}$ by counting multiples in the
enlarged box and summing over the possible gcds up to $2H$.

For fixed $\bfa,P,E_0$ each remaining fibre of \eqref{eq:map}
modulo $m$ in this part has size at most
\begin{equation}\label{eq:fibresize}
                     q^{o(1)}U_1 U_2 .
\end{equation}
Indeed $m\ge q^{1-\rho-\tau-2\gamma}$ exceeds both
$H^2$ and $F$ by fixed powers. Equality of $\bfz$ recovers
the entire normalized vector $\bfh/\xi$ modulo $m$ by
\eqref{eq:plane}. Hence all two-row minors for two candidates
$\bfh$ vanish modulo $m$ and therefore over the integers.
Equality of $\bft$ gives the same conclusion for $\bfk$
since the local scalar is a unit. Each rational direction
has $O(U_i)$ possible multiples for the respective vector by the gcd
restriction. For given $\bfh,\bfk$ we have at most
$2^{\omega(m)}$ possible classes of $j$, using a nonzero
coordinate of $\bft$ at each prime to solve for $j^2$.
Each class contains at most one $j$ in range.

Apply H\"older with exponents $2,b$ and the remaining mass
factor. We have $V\ge m^{1/(2n)}$. By \eqref{eq:fibresize}
and Proposition~\ref{prop:moment}, the cost of the dyadic
ranges relative to $U_1=U_2=1$ in this bound is
\[
      (U_1 U_2)^{1/b-(r-1)(1/2-1/b)}\le1 .
\]
Summing the dyadic ranges and the
$q^{o(1)}$ choices of $E_0$, the result is at most
\begin{equation}\label{eq:volume}
 q^{o(1)}
 \left(\frac{R_0(q'/d_0)^{D/2}}
                    {F' H^{2r}}\right)^{1/b}
                  \ll q^{-\Xi/b+o(1)} .
\end{equation}
Here the sum over forms and primes divided by $M_0$ costs
$O(R_0)$, and $m\le q'/d_0$. To verify the last inequality, replacing
$d_0,q'/d_0,F'$ by $d,q/d,F$ in this bound can only
increase it. Indeed the ratio inside the power is
\[
      g\frac{d_0}{d}\left(\frac{d}{gl d_0}\right)^{D/2}
           =\frac1l\left(\frac{d}{gl d_0}\right)^{D/2-1}\le1,
\]
where $l$ here is the constant factor modulus of
\eqref{eq:const}, so $gl=q/q'$. In this comparison we
ignore absolute rounding constants in $R_0$.
The single factor $R_0$ is
important for the six-cycle. Paying it once per displacement
coordinate would lose the range of three equal lengths.
Combining \eqref{eq:insert}, \eqref{eq:marks} and
\eqref{eq:volume} proves \eqref{eq:need}. For a prescribed
loss $q^\eps$, take $\eta<\min(\eps,\gamma)$ first and
absorb the factor $q^{\eta/2}$ in \eqref{eq:marks} together
with the remaining $q^{o(1)}$. This proves the ratio
estimate of Theorem~\ref{th:exponents}.

%% file: inverse.tex
\section{Inverse products and choices of lengths}\label{sec:inverse}

For \eqref{eq:inverse} we can start at \eqref{eq:triangle}
with $M=D_{q,a}$. Omit the first frequency altogether.
Use $q'=q$, $g=l=1$, $F'=F=1$ and the singleton $j=1$
in place of the averaging range in \eqref{eq:need}. In \eqref{eq:product}
the $B_0$ factor is now the trace for $D_{B_0,a'}$ with
a fixed unit $a'$ from the Chinese remainder theorem.
Its complete second moment is $q^{o(1)}$ by
\eqref{eq:pathbound} and the Weil bound for the entries.
The prime factors have the same form as before with $j=1$.
Thus \eqref{eq:Z} holds. The proof of
Section~\ref{sec:moves} goes through with the two different
centres in \eqref{eq:triangle}, as only linearity of the
phase was used. In \eqref{eq:fibresize} one no longer needs
to solve for $j$. The denominator in \eqref{eq:volume}
is $H^{2r}$, as prescribed by $s=0$. This saves $\Delta$
in the $2r$-th power, proving \eqref{eq:inverse} and
completing the proof of Theorem~\ref{th:exponents}.

\begin{proof}[Proof of Theorem~\ref{th:intervals}]
We may decrease $\eps$ as needed. In each case first check
the strict inequalities on $\Lambda$, $\Xi$, $t-\rho$ and
$\max(s,2t)+\rho<1$ in the limit $\gamma,v,\tau\to0$.
With fixed margins we then take $n$ sufficiently large and
$\gamma$ and, for ratios, $\tau$ sufficiently small and
positive.

For the first assertion take $d=\core$, $r=2$,
$s=t=1/3+\eps/4$. We have $\lambda=\rho\le1/3-\eps$,
$2t+\rho\le1-\eps/2$ and $5t-3/2+\rho/2>0$. Both terms
in $\Lambda$ are positive. For the unequal lengths take
$\rho=\lambda=0$, $s=1/5$, $t=0.338$. Here $3t>1$ and
$s+4t>3/2$, with room in both inequalities.

For the second assertion take $r=3$ and
\[
           \theta_0<s=t<\min(1/3,\theta_0+\eps/2).
\]
Then $t>\rho_0$, $2t+\rho_0<1$ and $7t>5/2-3\rho_0/2$.
Also $t>5/17>7/24$, so $\lambda\le1/6$ suffices for
$\Lambda>0$. These margins persist in a neighbourhood
of $\rho_0$. The two terms defining $\theta_0$ agree at
$5/17$, giving the common length exponent $12/17$.

For the last assertion take $r=2$, $s=\tau=0$ and $t$
slightly above $(3-\rho_0)/8$. Indeed at that threshold
$t>\rho_0$, $t>1/3$, $2t+\rho_0<1$ and
$2t>(1+\rho_0)/2$. Increasing it slightly gives also
$4t>3/2-\rho_0/2$. Again these strict inequalities persist
near $\rho_0$, with $\lambda\le\rho$.
\end{proof}

For the ratio matrix the extra frequency in \eqref{eq:prime}
is what changes the volume condition for $r=2$ from
$4t>3/2-\rho/2$ to $5t>3/2-\rho/2$ for equal exponents.
At a prime this already leaves room at $t=1/3$.
The remaining obstruction there is the last range of
\eqref{eq:Z}. For $r=3$ that obstruction recedes but the
volume requirement at a prime becomes $7t>5/2$. This
explains why the divisor condition in the equal length
example of Section~\ref{sec:products} has not disappeared.

%% file: progressions.tex
\section{Returning to residue classes}\label{sec:progressions}

We prove the assertions in Section~\ref{sec:products}. In
the range below $AB=X^{2/3}$ the coefficients in the third
variable can repeat modulo a denominator obtained after
completion. We keep track of these repetitions before using
the interval estimates.

\subsect{Completion}
We use the argument of \cite[Sections 17 and 18]{Quo}.
Let $\widehat f(t)=\int f(x)e(-tx)\dd x$ and
$S(h,k;q)=\st_{w\bmod q}e_q(hw+k/w)$ with $S(h,k;1)=1$.
Fix a unit $y$ modulo $q$. Apply Poisson summation in
$m,n$ with residue classes $w,a/(yw)$ and sum over unit
$w$. The terms with either frequency zero are independent
of $a$. The subtracted term in \eqref{eq:discrepancy} is
the average over the reduced classes, with the weights held
fixed at their chosen values. Thus it suffices to bound,
uniformly for those weights and any reduced class,
\begin{equation}\label{eq:poisson}
 \frac{AB}{q^2}\sum_{\substack{y\sim Y\\(y,q)=1}}\gamma_y
       \sum_{hk\ne0}\widehat f(hA/q)\widehat g(kB/q)S(h,ak/y;q).
\end{equation}
For fixed small $\zeta>0$ truncate at $|h|\le X^\zeta q/A$,
$|k|\le X^\zeta q/B$, at cost $O(X^{-100})$. Indeed one
can integrate by parts more than $2+110/\zeta$ times and
use $|S|\le q$ and $\sum|\gamma_y|\le YX^{o(1)}$.
An empty frequency interval gives no contribution.

Suppose $AB\ge X^w$, where all cases below allow $w\ge11/17$.
The Weil bound $|S(h,k;q)|\ll q^{1/2+o(1)}(h,k,q)^{1/2}$
\cite[Chapter 11]{IK} gives
$O(X^{2\zeta+o(1)}Y\sqrt q)$ for the truncated sum, by
summing $e^{1/2}/e^2$ over common divisors $e$ of the
nonzero frequencies. This saves a power over $X/q$ for
$q\le X^{2/5}$ since $1-w+2\zeta+3/5<1$.

For larger $q$ use Selberg's identity
\[
           S(h,k;q)=\sum_{e\mid(h,k,q)}
                         e S(1,hk/e^2;q/e)
\]
as in \cite[(2)]{HK} or \cite[(1.1)]{XiS}.
For $e\mid(h,k,q)$ take $h=eh'$, $k=ek'$, $Q=q/e$.
The factor $ak/y$ in \eqref{eq:poisson} is lifted using an
inverse modulo $q$ before the identity, so the new argument
is $a h'k'/y\bmod Q$ even when $e$ and $Q$ have common factors.
Put $H_0=q^2/(AB)$. Group the frequencies by $x=h'k'\ne0$.
We have
\[
          |x|\le X^{2\zeta}H_0/e^2=o(Q)
\]
since $q\le X^{1/2+\delta}$ and $2\zeta+1/2+\delta<w$.
The coefficient of each $x$ is $O(X^{o(1)})$ by the divisor
bound, with Euclidean norm $\ll X^{\zeta+o(1)}\sqrt{H_0}/e$
for the vector. The $y$ coefficient, grouped modulo $Q$,
has Euclidean norm at most
$X^{o(1)}\sqrt Y(1+Y/Q)^{1/2}$ up to an absolute constant,
by Cauchy. The same count holds in a progression of unit step
modulo $q$, meaning a step coprime to $q$.

Let $G_Q$ be the norm of $A_Q$ on the resulting intervals
of lengths $\ll X^{2\zeta}H_0/e^2$ and $\ll Y$, taking all
columns if necessary. Since $S(1,ax/y;Q)=Q A_Q(x,y)$,
the contribution of this divisor relative to $X/q$ is
\begin{equation}\label{eq:cost}
 \ll X^{\zeta+o(1)}
       \frac{q}{e\sqrt X}(1+Ye/q)^{1/2}G_Q
 \ll X^{\zeta+o(1)}\frac{q}{\sqrt{e X}}G_Q .
\end{equation}
In the last inequality we used $Y<q$.
There are $X^{o(1)}$ divisors.

\subsect{Which moduli require a saving}
Fix a small $\beta>0$ and take $\delta+\zeta<\beta/2$.
Contraction suffices in \eqref{eq:cost} for
$q<X^{1/2-\beta}$ or $e>X^\beta$. Hence we may take
\begin{equation}\label{eq:Qr}
   Q\ge X^{1/2-2\beta},\qquad
       |I|\ll X^{1-w+2\delta+2\zeta},\qquad
       |J|\ll X^{1-w}.
\end{equation}
For the unrestricted average keep the moduli with
$\core\le q^{0.249}$, and for the averages with a divisor
condition keep those with $\core\le X^\beta$. We will give
the individual estimates on these sets.

The discarded moduli are inexpensive in the average. For
each unit $y$ the number of representations of $mn$ in
a given reduced class, for the indicated ranges of $m,n$,
is $\ll X^{o(1)}(1+AB/q)$ by the divisor bound. The same
estimate holds for the expected mass. It follows that
$|\mathcal D(q,a)|\ll X^{1+o(1)}/q$ since $q<AB$.
This also holds for \eqref{eq:sharp}. The number of powerful
integers up to $Z$ is $O(\sqrt Z)$ by writing each as a
square times a cube. Thus the sum of $1/q$ on $\core>X^\beta$
is $O(X^{-\beta/2+o(1)})$. In the unrestricted case
$q^{0.249}>X^\beta$ in the remaining range, so the same
estimate applies.

In all remaining terms $Q_*\le\core$. For the unrestricted
case we take $\beta=0.0003$ and have $Q_*\le Q^{1/4}$, since
$0.249(1/2+0.00012)<(1/2-2\beta)/4$. Use $d=Q_*$.
In the other cases
let $d'$ be the original divisor of $q$ and put
\[
        d=(Q,\lcm(\core,d')),\qquad
        Q_*\mid d\mid Q,\qquad d'/e\le d\le X^\beta d'.
\]
Here too $Q_*\le Q^{1/6}$. Since $\log q-\log Q=\log e$,
\begin{equation}\label{eq:drift}
        |\log_Q d-\log_q d'|\le\frac{2\beta}{1/2-2\beta}.
\end{equation}

\subsect{Paying for a partition at the largest modulus}
Write $z=1/2+\delta$. Suppose a bound $Q^{-G+o(1)}$ for
the restricted ratio matrix holds uniformly with lengths
$Q^{1-s},Q^{1-t}$ and $0<G<1/2$. Sufficient conditions are
\begin{equation}\label{eq:pay}
     w>z(1+s)+2\zeta,\qquad 1-w<z(1-t),\qquad
                  \delta+\zeta<zG .
\end{equation}
Indeed, use the actual first length $O(X^{2\zeta-w}Q^2)$
from the product of the two divided frequencies. It is
$o(Q^{1-s})$ by the first condition. In the $y$ variable
partition the original progression into blocks of length
at most $Q^{1-t}$. Inside a block there are no repetitions.
Start here from the original coefficients $\gamma_y$.
The sum of their squared norms on these blocks is at most
$X^{o(1)}Y$. Cauchy's inequality on the list of blocks
therefore gives the following bound relative to $X/q$
\begin{equation}\label{eq:partition}
       \ll X^{\zeta-1/2+o(1)}
                  Q^{1-G}(1+X^{1-w}/Q^{1-t})^{1/2}.
\end{equation}
The bound without the $o(1)$ increases with $Q$, since
the two exponents after squaring are $2-2G$ and $1+t-2G$,
both positive. At $Q=X^z$ the parentheses
are bounded by the second condition. The last condition
gives the saving. In particular we need not fit the entire
second support inside the shorter interval at the smallest $Q$.

\begin{proof}[Proof of Theorem~\ref{th:products}]
For part 1 use $w=2/3+2\delta+\xi$. We may take
$\xi$ small. In Theorem~\ref{th:exponents} use
\[
  r=2,\quad n=6,\quad s=1/3,\quad \gamma=0.002,\quad
          \tau=0.00051,\quad
          \frac13+\frac{8\delta}{3z}<t<0.3341
\]
with $t$ sufficiently close to the lower endpoint. For
$0\le\lambda=\rho\le1/4$ one has
$\max(s,2t)+\rho+\tau+2\gamma<1$. Also
$3t-1>8\delta/z$, and all the other terms in $\Delta$
exceed $0.00192\ge8\delta/z$. Indeed $\Xi$ is smallest
at $\rho=0$, where
\[
       \Xi/b\ge (1/6-0.008-1/12)/38>0.00198 .
\]
The term $(t-\rho-5\gamma-v)/2$ is smallest at $\rho=1/4$
and is greater than $0.005$. Thus $G=\min(\tau/2,\Delta/8)$
has a uniform margin over $\delta/z$. At the lower endpoint
for $t$, $z(1-t)=1/3-2\delta$. This proves that the first
two inequalities in \eqref{eq:pay} hold with a margin for
our choice of $t$ and sufficiently small $\zeta$. Take
$\zeta$ also small enough for the third and for
$\delta+\zeta<\beta/2$. This proves the individual bound.

For part 2 put $w=(1+\theta_0)/2+\xi$ as in \eqref{eq:w}.
Apply Theorem~\ref{th:intervals}(2) at $Q$ with margin
$\eps=\xi$, so $s=t=\theta_0+\xi$, decreasing $\xi$
first if needed. We may decrease the saving exponent $G$
to ensure $G<1/2$. Choose the initial divisor neighbourhood
and $\beta$ small enough for \eqref{eq:drift}. Then take
$\delta,\zeta$ sufficiently small for \eqref{eq:pay}
and $\delta+\zeta<\beta/2$. This works since at
$\delta=\zeta=0$ both support inequalities have margin
$\xi/2$ and the norm saves a fixed power. This proves
the individual bound in part 2. In both cases summation
and the treatment of discarded moduli give the averages.
The compact range for three equal lengths follows by a finite
cover because $\theta_0<1/3$ at every interior point.
\end{proof}

\subsect{Explicit exponents}
For Theorem~\ref{th:levels} take $\zeta=10^{-7}$,
$\beta=11\delta/5$. In the cases with a prescribed divisor
the right hand side of \eqref{eq:drift} is less than $0.001$,
so the following ranges of $\rho=\log_Q d$ cover the
requirements. Each finite decimal here is exact. Use $s=t$
in Theorem~\ref{th:exponents}. The column $\Delta_0$ is
a strict lower bound on $\Delta$.
\begin{center}
\setlength{\tabcolsep}{4.2pt}
\small
\begin{tabular}{ccccccccc}
\toprule
$w$ & $10^5\delta$ & $r$ & $\rho$ & $t$ & $\tau$ & $n$ &
 $\gamma$ & $\Delta_0$\\
\midrule
$2/3$ &5&3&$[0.214,0.266]$&0.33315&0.00022&7&0.00125&0.00122\\
$2/3$ &5&3&$[0.245,0.286]$&0.33315&0.00022&10&0.00125&0.00122\\
$2/3$ &5&3&$[0.274,0.301]$&0.33315&0.00022&16&0.00125&0.00122\\
$2/3$ &1&3&$[0.159,0.290]$&0.33325&0.00005&12&0.000255&0.000247\\
$2/3$ &1&3&$[0.290,0.327]$&0.33325&0.00005&83&0.000255&0.000247\\
$0.655$ &1&3&$[0.264,0.284]$&0.30994&0.00005&15&0.000255&0.000247\\
$0.655$ &1&3&$[0.280,0.296]$&0.30994&0.00005&29&0.000255&0.000247\\
\bottomrule
\end{tabular}
\end{center}
For verification use $\lambda\le1/6$ in \eqref{eq:Xi},
and put $z=1/2+\delta$. In each row
\begin{align*}
 2t+\rho+\tau+2\gamma&<1,& \Delta_0&<\Delta,\\
 1-w&<z(1-t),& z(1+t)+2\zeta&<w,\\
 \Delta_0/(4r)&<\tau/2,&
                  \delta+\zeta&<z\Delta_0/(4r).
\end{align*}
These follow by substitution at the two endpoints, since all
the inequalities for $\rho$ are affine after resolving the
minimum. For example in the first row $\gamma=0.00125$,
and $\Xi/b$ is smallest at $\rho=0.214$ where it equals
\[
  \frac{7(0.33315)-2.5+1.5(0.214)-4(0.00125)-0.786/14}{72}
                 >0.00127.
\]
The inequalities for all seven rows are also checked in
the supplementary Lean file. We have verified \eqref{eq:pay}
with $G=\Delta_0/(4r)$, which proves
Theorem~\ref{th:levels}.

\subsect{Sharp domains}
We give the passage to \eqref{eq:sharp} to specify the
uniformity in the choice of domain. Fix the saving $c_0>0$
and truncation parameter $\zeta$ of the individual smooth
bound. Take $W=\lfloor X^\nu\rfloor$ with
$0<2\nu<\min(c_0,\zeta)$. We can use bumps supported in
$[1/2,3]$ with $i$-th derivatives $O_i(W^i)$ since only
the Fourier tail uses derivatives. Integration by parts at
$|t|\ge X^\zeta$ still makes the tail negligible with
enough derivatives. The low frequencies use just $L^1$
bounds.

Partition unity on $[1,2]$ in $m/A$ by nonnegative scaled
smooth translates of spacing $1/W$ and width $2/W$.
For example normalize the integer translates of a bump
supported in $[-1,1]$ and positive in its interior, then
rescale. If $A<W$ use a separate bump for each integer,
of radius $1/3$ in the original variable. Do the same for
$n/B$. There are $O(W^2)$ products.

For each $y$ choose a maximizing domain. By duality it
suffices to bound $\sum_y\omega_y E_y$ with $\omega_y\ge0$
and $\sum_y\omega_y^2\le Y$. Each bump product supported
inside the domain on the integer lattice costs
$O(X^{1-c_0}/q)$ after summing over $y$, by including its
selection and the sign of the desired discrepancy in the
coefficient. On a boundary product bound both positive
measures by their mass on the whole product. Their sum
there is at most the absolute discrepancy plus twice the
expected mass. The absolute discrepancy costs the same
as before by choosing the sign separately.

For fixed $y$ all boundary products together have expected
mass $\ll X^{o(1)}AB/(qW)$. Indeed for $A,B\ge W$
the rectangle sides and monotone graph meet $O(W)$ cells
of the grid, including vertical segments at jumps.
Bounded overlap gives $O(W)$ products, each containing
$O(AB/W^2)$ integer pairs. If $A<W$ fix each integer $m$
separately. Its vertical section is an interval, so only
$O(1)$ boundary products occur on this line, each with
$O(B/W)$ integers. Horizontal sections are also intervals,
giving the case $B<W$. Both lengths cannot be below $W$.
Use $1/\varphi(q)\le q^{-1+o(1)}$ and $\sum\omega_y\ll Y$.
The final bound is
\[
           \ll W^2 X^{1-c_0}/q+X^{1+o(1)}/(qW).
\]
This saves a power. The discarded moduli were already
covered by the whole rectangle bound. This proves
Corollary~\ref{cor:sharp}.

%% file: fourier.tex
\section{Fourier transforms of the cycles}\label{sec:fourier}

We now prove the two finite field estimates in
Section~\ref{sec:kernels}. A difficulty with a product such as
$T_6$ is that an upper bound for generic values says little about
its correlations after translation. We will need irreducibility on
a plane and a way to distinguish different planes with the same
direction but different parameters. We get both from the values
on a coordinate hyperplane. This requires keeping a term of order
$P^{-1/2}$ even where we know the leading term.

\subsect{Conventions}
We work over a finite field of sufficiently large characteristic $p$,
and over all its finite extensions, writing $P$ for the cardinality
at which we take traces. Additive characters are extended by the trace.
We use geometric Frobenius, coefficients in $\overline{\Q}_\ell$
with $\ell\ne p$ and a fixed identification with $\CCo$. We choose
half Tate twists using the positive real square root. A local system
is a lisse $\overline{\Q}_\ell$-sheaf. Geometric statements allow an
extension of the field of constants. In particular all comparisons
of inertia representations below are geometric.

For the normalized Kloosterman sums and sheaves we use
\[
 \begin{aligned}
  K_d(t)&=P^{-(d-1)/2}
    \st_{w_1,\ldots,w_{d-1}}
      \psi\left(\sum_i w_i+\frac{t}{w_1\cdots w_{d-1}}\right),\\
  t_{\Klo_d}(t)&=(-1)^{d-1}K_d(t)\quad(t\ne0).
 \end{aligned}
\]
Here $t_F$ denotes the trace function of $F$, and $\Klo_d$ is
on $\GG$. We use $K=K_2$, $\Klo=\Klo_2$. Values $K_d(0)$ will
refer to the sum. The sheaves are geometrically irreducible of
weight zero, with a single unipotent block at zero. At infinity
they have slope $1/d$. On $z^d=t$ the characters of wild
inertia are those of $\LL_{\psi(d\zeta z)}$, with $\zeta^d=1$.
For $d=2$ the determinant is trivial after normalization and the
geometric group is $\SL_2$. See \cite[Sections 1 and 2, especially
Theorem 1.1]{FW} and \cite[Section 3.2]{FKM}. The hypothesis
$d\mid P-1$ for the description at infinity can be met by extending
constants. We use only $d=2,3,4$.

\subsect{The top constituent}
We will use either the whole cycle or a path of even length.
Let $d$ now count the vertices, with one coordinate per vertex.
Write $E_G$ for the tensor product over the edges of a graph $G$
of $\Klo(1/(xy))$, with $x,y$ the coordinates at the ends of the
edge and the notation denoting pullback. This is a local system
on the torus. It is geometrically irreducible. Indeed one can
specialize one side of the bipartition to $x_i=a_i z$ and
the other side to $y_j=b_j$, with nonzero constants making all
edge products $a_i b_j$ distinct. The corresponding homotheties
of $\Klo$ in $1/z$ have independent $\SL_2$ groups, by
\cite[Section 3.2 and Proposition 3.7]{FKM} and the
Goursat--Kolchin--Ribet criterion. Equivalently, two different
scalings have different adjoint representations by their wild
characters, so no two factors of the Lie algebra can be identified.
The tensor product restricted to this curve is irreducible.

Let $j$ be the inclusion of the torus in $\Aaff^d$. Use Fourier
transform with kernel $\LL_{\psi(\bfx\cdot\bfh)}$, direct image
with compact supports, shift $[d]$ and twist $(d/2)$. Put
\begin{equation}\label{eq:perverse}
  \PP_G=\FT_d(j_!(E_G[d])),\qquad
  \MM_G=\FT_d(j_{!*}(E_G[d])) .
\end{equation}
The shift before transforming and the shift of Fourier transform
cancel each other's sign on traces. Hence $\PP_G$ has trace
$P^{-d/2}$ times the unnormalized Fourier sum of the product of
the $K$ on the edges. There are an even number of edges. For a
cycle this is $T_{2r}$. On an open set where the complex is
concentrated in degree $-d$, the trace of the \emph{ordinary}
sheaf in that degree is $(-1)^d$ times the trace of the complex.
This second sign matters for paths.

We recall the facts about \eqref{eq:perverse} that we need.
See \cite[Sections 4.1, 5.3 and 5.4]{BBD} and
\cite[(1.3.2.2)--(1.3.2.4)]{Lau}. The affine open immersion gives
a perverse extension by zero. Its weights are at most $d$, and
its only weight $d$ constituent is the intermediate extension,
with multiplicity one. Indeed that extension is a pure quotient.
Any other constituent of the same weight would be on the boundary
and would yield a geometric quotient on the boundary by geometric
semisimplicity of the top graded piece. Adjunction excludes this.
The normalized Fourier transform is an exact equivalence on
perverse sheaves and preserves purity, by the weight bound for
direct image with compact supports and compatibility with duality.
Thus $\MM_G$ is geometrically simple, pure of weight $d$ and
the only constituent of $\PP_G$ of that weight. Every other
constituent has weight at most $d-1$ and has inverse Fourier
transform supported on the boundary.

\subsect{Uniformity}
Here and below, a bounded degree for a closed set bounds the sum
of the degrees of its geometric components. We explain our use
of quantitative sheaf theory once, including for families over
parameter spaces. We use \cite[Theorems 6.8, 6.15 and 6.23,
Propositions 6.21 and 6.24, Lemmas 6.25 and 6.26]{QST}.
All starting complexes have bounded complexity. One may construct
the Kloosterman sheaves by the displayed sums on tori, or by
successive Fourier transforms using inversion. In affine charts
an inverse is introduced by an equation $uv=1$. The
Artin--Schreier sheaf of a linear form has bounded complexity.
The bounds for the six operations and for polynomial maps then
apply to all the transforms, pullbacks and tensor products.
They bound the sum of the complexities of the perverse
constituents, and also the ordinary cohomology sheaves.
They give bounded stalk dimensions and compactly supported
Betti numbers. These assertions are uniform in the additive
character and in the field.

In particular on a smooth irreducible parameter space we can
arrange lissity and constant rank on the complement of a proper
closed set of bounded degree. For further restrictions to
subvarieties of bounded degree one applies the same results
in the fixed embedding, removing the singular locus as needed.
A finite stratification with bounded degrees suffices to make
all the ordinary cohomology sheaves lisse. This also follows
by applying the lissity assertion successively in decreasing
dimension. Subquotients of lisse sheaves on these opens, when
specified at the generic point, extend over the same opens by
surjectivity on fundamental groups. All open conditions used
for sums over the base field may be taken over that field.
For instance one can impose simultaneous lissity for all geometric
constituents, a collection of bounded size stable under Frobenius,
or use the arithmetic complexes directly. When a fixed moment is
involved the constants may depend on its order.

\subsect{One-dimensional Fourier calculations}
It is useful to denote by $E$ the operation on trace functions
\begin{equation}\label{eq:E}
  Ef(t)=-P^{-1/2}\st_x\psi(t/x)f(x),\qquad
  \st_x D_1(u,x) f(x)=E^2f(1/u).
\end{equation}
The second identity follows by summing first over the intermediate
variable. At the level of complexes it follows by composition
of the two kernels and the same change of variables. In each
application of $E$ one inverts on $\GG$, extends by zero to the line
and takes normalized Fourier transform. At a singular point
inside $\GG$ we keep the stalk already supplied by the preceding
operation. For a geometrically irreducible middle extension on
$\GG$ with no inertia invariants at infinity, this extension by
zero after inversion is intermediate. Fourier transform preserves
simplicity and purity in perverse normalization. We return to
ordinary sheaves by removing the shift when the result has positive
generic rank.

We record the local rules used in the next two sections. They
refer to the input \emph{after} inversion. By stationary phase
and local Fourier transform \cite[(2.3.2.1), (2.3.3.1), (2.4.3)
and (2.5.3.1)]{Lau}, in the form
\cite[Theorem 2.1]{RL} for the wild parts and finite singularities,
\begin{itemize}
\item a positive slope $a$ of dimension $n$ at zero gives
slope $a/(1+a)$ of dimension $(1+a)n$ at infinity,
\item a slope $0<a<1$ of dimension $n$ at infinity gives
slope $a/(1-a)$ of dimension $(1-a)n$ at zero,
\item a linear Artin--Schreier character of nonzero coefficient
at infinity, times a tame character, gives a finite nonzero
singularity with one tame dimension of vanishing cycles.
Conversely such a singularity gives one dimension of slope one
at infinity.
\end{itemize}
For the last rule the dimension at an interior singularity of an
ordinary middle extension is the rank minus the dimension of
inertia invariants. A rank one character of slope one has the
indicated form, by the local Artin--Schreier description
(a simple polar part) up to a tame character. We will never
have input slopes above one at infinity. We check the total
rank using Grothendieck--Ogg--Shafarevich. In particular a
nontrivial quadratic tame character at zero for the extension
by zero gives a quadratic tame character at infinity by
\cite[(2.5.3.1)(ii)]{Lau}.

%% file: faces.tex
\section{Two terms on a face of the four-cycle}\label{sec:faces}

For the four-cycle use coordinates $(x,X,y,Y)$ and frequencies
$(h,g,k,l)$. On the nonzero elements, as matrices, we have
\begin{equation}\label{eq:square}
 D_1^2=1-c_P\ind\ind^t,\qquad c_P=P^{-1}+P^{-2}.
\end{equation}
Here $1$ is the identity and $\ind$ is the column of ones.
Indeed, in the intermediate sum over $x$ use $1/x$ as variable.
Including zero in that variable gives $\ind_{y=Y}-1/P$ by
orthogonality. Removing zero costs $K(0)^2/P=P^{-2}$.
Also
\[
  \st_y\psi(ky)D_1(x,y)=K_3(k/x)
\]
including $k=0$, when both sides equal $P^{-1}$.

\begin{lem}\label{lem:fourface}
For $h(k+l)\ne0$ we have
\begin{align}
  T_4(h,0;k,l)
   &= H(h(k+l))+P^{-1}
                  +(P^{-1/2}+P^{-3/2}) S_3(h,k,l),\label{eq:face4}\\
  H(t)&=P^{-1}\st_{v,w}\psi(v+w)\big(K(t/(vw))^2-1\big),\notag\\
  S_3(h,k,l)&=-P^{-1/2}\st_x\psi(hx)K_3(k/x)K_3(l/x).\notag
\end{align}
On the torus $H$ is the trace of a geometrically irreducible
system $\HH$ of rank five, pure of weight zero. For nonzero
$A,B$ over algebraically closed constants,
\begin{equation}\label{eq:scale}
      \HH(A t)\simeq\HH(B t)\quad\Longrightarrow\quad A=B
\end{equation}
even for a geometric isomorphism on a dense open. Its inertia
at zero contains a nontrivial unipotent element.

On a dense open, $S_3$ is the trace of a geometrically irreducible
system $\SSS_3$ of rank twelve, pure of weight zero. Its
intermediate extension has inverse Fourier transform of full
support in the three variables.
\end{lem}

\begin{proof}
Sum first in $X$ using \eqref{eq:square}. The equality $y=Y$
leaves
\[
  P^{-1}\st_{x,y}\psi(hx+(k+l)y)K(1/(xy))^2.
\]
The two changes of scale give $H(h(k+l))$ and the constant
$P^{-1}$. The term $-c_P$ of \eqref{eq:square} gives the last
term of \eqref{eq:face4}.

\subsect{Recovering the scale}
On $t\ne0$, $H$ is obtained by applying $E$ twice to
$f_0=K^2-1$, the trace of $\Sym^2\Klo$. This initial system
is irreducible. At zero it is tame. At infinity it has a
quadratic tame line and a part of slope $1/2$ of dimension two.
On $z^2=t$ the two wild coefficients are $\pm4$.
For the tame line, inertia interchanges the two lines of
$\Klo$ with determinant one, so acts by the sign on their
symmetric product.

For an input to $E$ tame at zero with a quadratic line and
slope $1/m$ of dimension $m$ at infinity, the inverted
extension by zero is intermediate. The local rules of
Section~\ref{sec:fourier} give a quadratic line and slope
$1/(m+1)$ of dimension $m+1$ at infinity after Fourier transform,
with tame monodromy at zero and no interior singularity.
Indeed for nonzero dual parameter the two Swan conductors in
the compactly supported sum are $1$ and $m+1$, and only $H_c^1$
contributes. These local contributions account for the whole
rank. Thus for $m=2$, then $m=3$, we get simple pure transforms
of ranks four and five on the torus.

The operation $E$ commutes with pullback by homotheties, since
inversion and Fourier transform each invert the scale.
An isomorphism on a dense open extends to the intermediate
extensions. At either step these are the actual transforms
on the entire line, by simplicity. Inverting both steps in
\eqref{eq:scale} gives an isomorphism between the two scaled
copies of $\Sym^2\Klo$. Their wild characters have coefficients
$\{\pm4\sqrt A\}$ and $\{\pm4\sqrt B\}$ on the quadratic
cover. Distinct simple polar parts give distinct
Artin--Schreier characters. This proves \eqref{eq:scale}.

To see the inertia at zero, evaluate the Fourier transform on
the line, using \eqref{eq:E} also at the dual point zero.
By orthogonality $\sum_x K(x)^2=P-1$. Hence
\[
  \st_x f_0(x)=-P^{-1},\qquad
  \st_t Ef_0(t)=P^{-1/2}\st_x f_0(x)=-P^{-3/2},
        \qquad E^2 f_0(0)=P^{-2}.
\]
The last value is the trace on inertia invariants. It is
important here to use \eqref{eq:E}, since the substitutions
giving $H$ in \eqref{eq:face4} require $t\ne0$.
This calculation over all extensions gives one eigenvalue,
of weight $-4$. By \cite[Theorem 1.8.4]{Del} the invariants
of a pure weight zero system with finite inertia would have
weight zero. Inertia is quasi-unipotent, so some power of an
inertia element is nontrivial unipotent.

\subsect{The path in three variables}
Use \eqref{eq:perverse} for the two edges $(x,y),(x,Y)$.
We compute the transform with compact supports on a dense
open. For $x\ne0$, the transforms in $y,Y$ give the two
rank three sheaves of arguments $k/x,l/x$ on $kl\ne0$.
This is the usual integral construction of the Kloosterman
sheaf, or follows by Fourier transform after inversion,
with zero stalk at zero before the transform. For $kl(k+l)\ne0$
the tensor product on the $x$-torus is totally wild of slope
$1/3$ at zero. On the cubic cover its coefficients are
$3(\sqrt[3]k+\sqrt[3]l)$ for the separate choices of roots.
At infinity it is tame. Twisting by $\psi(hx)$ with $h\ne0$
gives Swan conductors $3$ and $9$. The compactly supported
cohomology is concentrated in degree one, of dimension twelve.
It is pure after normalization because the invariants and
coinvariants vanish at both ends, so compactly supported and
ordinary cohomology agree. Its normalized trace is $S_3$,
with the minus sign of the last one-dimensional transform.

This computes the actual generic cohomology of $\PP_G$ in
degree $-3$, by base change for compact supports. Its purity
and positive rank imply that it comes entirely from $\MM_G$.
Thus it is geometrically irreducible and the inverse Fourier
transform of its intermediate extension has full support,
as claimed.
\end{proof}

We will return to one more face of this path. For $hl\ne0$,
\begin{equation}\label{eq:secondface}
            S_3(h,0,l)=-P^{-1}K_4(hl)
\end{equation}
by the value of $K_3(0)$ and one more Kloosterman summation.
The system with trace $-K_4(hl)$ is geometrically irreducible,
by the projection $(h,l)\mapsto hl$ in torus coordinates. Its
intermediate extension also has inverse Fourier transform of
full support, this time in two variables. Indeed transforming
$\Klo(1/(xY))$ first in $Y$ and then in $x$ gives just this
system on $hl\ne0$, with intermediate extensions at both steps
on the generic fibres by total wildness at zero. Equivalently,
the normalized two-variable transform with compact supports
has this pure trace in degree $-2$, and the reasoning for
\eqref{eq:perverse} applies to a single edge with its minus
sign retained.

%% file: paths.tex
\section{Two ways of cutting the six-cycle}\label{sec:paths}

Cutting at a vertex of frequency zero gives a four-cycle and
a path on five vertices. For the estimate when all frequencies
are nonzero we will instead keep two opposite vertices fixed.

\subsect{Removing a vertex}
When $h_3=0$, \eqref{eq:square} gives
\begin{align}
  T_6(\bfh;\bfk)&=T_4(h_1,h_2;k_1+k_3,k_2)-c_P U,\label{eq:face6}\\
  U&=\st_{x_1,x_2,y_1,y_2,y_3}
      \psi\left(h_1x_1+h_2x_2+\sum_i k_i y_i\right)
         \prod_{i=1}^2D_1(x_i,y_i)D_1(x_i,y_{i+1}).\notag
\end{align}
The path $U$ is a product of contractions between two character
vectors, so $|U|\le P$. Write
\[
        S_5=-P^{-1/2} U,\qquad
       -c_P U=(P^{-1/2}+P^{-3/2})S_5 .
\]

\begin{lem}\label{lem:five}
On a dense open, $S_5$ is the trace of a geometrically
irreducible system $\SSS_5$ pure of weight zero and of rank
$108$. The inverse Fourier transform of its intermediate
extension has full support in the five variables.
\end{lem}

\begin{proof}
We compute as in the last part of Lemma~\ref{lem:fourface}.
Transforming in $y_1,y_3$ leaves two factors of rank three.
For $y=y_2$ the two branches now have the form
\[
  R_{h,k}(y)=P^{-1/2}\st_x\psi(hx)K_3(k/x)K(1/(xy))
\]
with $(h,k)=(h_1,k_1)$ and $(h_2,k_3)$. For $hk\ne0$ this
is $E^2$ applied to $\psi(hx)K_3(k/x)$ and evaluated at $1/y$.
The identity is one of complexes after the normalizing shifts
by \eqref{eq:E}.

At the first Fourier transform the input
$\psi(h/z)K_3(kz)$ has slopes $1$ at zero and $1/3$ at
infinity, both of dimension three. The output has slope
$1/2$ of dimension six at infinity and wild part of slope
$1/2$ of dimension two at zero. There is no singularity
inside the torus. The next transform, followed by inversion,
gives slope $1/3$ of dimension nine at $y=0$ and wild part
of slope one of dimension one at infinity, again with no
interior singularity. Both zero extensions are intermediate.
At each transform the input at zero is totally wild and at
infinity has slopes below one. Thus for nonzero dual parameter
the rank is the input rank plus its Swan conductor at zero.
We have obtained a pure lisse system of rank nine on the
$y$-torus.

For the product of the two branches we need to know that
the wild characters at zero cannot cancel generically.
The part of the final transform in question comes solely
from the local Fourier transform from zero to infinity at
both steps. At the first zero the tame block of $\Klo_3(kz)$
has three trivial successive quotients. The local transform
is exact. Replacing the block by these quotients gives three
copies of the calculation starting from $\psi(hx)$.
By \eqref{eq:E} the latter gives $K_3(h/y)$, also as a
sheaf by the two integral kernels. Consequently the inertia
characters at zero are those of $\Klo_3(h/y)$ repeated
three times after semisimplification. For $h_1+h_2\ne0$ the
product is totally wild of slope $1/3$.

The final twist by $\psi(k_2 y)$ makes the whole representation
of slope one at infinity for generic $k_2$. Indeed before
twisting the slopes are at most one. For each branch the
one-dimensional wild part on inertia has a linear
Artin--Schreier character up to tame twist. If the two
linear coefficients are $b_1,b_2$, exclude
$k_2\in-\{0,b_1,b_2,b_1+b_2\}$. This works also when
some sums coincide. The two
Swan conductors are now $27$ and $81$. Only $H_c^1$
contributes and it is pure after normalization by vanishing
of the local invariants and coinvariants. This gives
rank $108$. The calculation uses the extension by zero in
all five original variables. In degree $-5$ the trace is
$S_5$, since the perverse trace is $P^{-1/2}U$. As for
$\SSS_3$, purity singles out the transform of the
intermediate extension and proves both remaining claims.
\end{proof}

\subsect{Fixing opposite vertices}
For nonzero $h,k,v$ put
\[
 C_{h,k}(u,v)=\st_{x,y}
       D_1(u,x)\psi(hx)D_1(x,y)\psi(ky)D_1(y,v).
\]

\begin{lem}\label{lem:three}
As a function of $u\ne0$, $\sqrt P\,C_{h,k}(u,v)$ is, up to
sign, the trace of a geometrically irreducible pure weight
zero system of rank twenty. Its tame part at $u=\infty$ has
dimension eighteen. The conductors are uniformly bounded.
\end{lem}

\begin{proof}
Start with $f(y)=\psi(ky)K(1/(yv))$, ignoring an overall sign.
Use the four steps
\[
 F_1=Ef,\quad F_2=EF_1,\quad
 F_3=E\big(\psi(hx)F_2(1/x)\big),\quad F_4=EF_3 .
\]
Then $F_4(1/u)=\sqrt P\,C_{h,k}(u,v)$ by \eqref{eq:E}.
Here is the calculation of the wild parts. An entry $a[n]$
means slope $a$ of dimension $n$. The last column gives the
total dimension of the vanishing cycles inside the torus.
\begin{center}
\begin{tabular}{ccccc}
\toprule
 & Rank & Zero & Infinity & Interior\\
\midrule
$F_1$ & $4$ & $1[1]$ & $\tfrac12[4]$ & $0$\\
$F_2$ & $6$ & none & $\tfrac13[6]$ & $1$ (tame)\\
$F_3$ & $13$ & $\tfrac12[4]$ & $\tfrac12[12],\,1[1]$ & $0$\\
$F_4$ & $20$ & $1[2]$ & $\tfrac13[18],\,\tfrac12[2]$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
Indeed the first Fourier input is $\psi(k/z)K(z/v)$ with
slopes one and $1/2$ in dimension two. The second input
has slope $1/2$ in dimension four at zero. Its wild part at
infinity has dimension one of slope one, hence gives a
single nonzero singular point with one tame dimension of
vanishing cycles. For the third input $\psi(h/z)F_2(z)$,
the twist at zero gives slope one on all six dimensions.
At infinity the slope is $1/3$. The interior point from the
second step contributes the additional dimension of slope
one at infinity of $F_3$. The fourth input has at zero the
two slopes from infinity of $F_3$ and at infinity the wild
part of slope $1/2$ of dimension four. This gives the last
row by the rules of Section~\ref{sec:fourier}.

In all four steps the Fourier input is totally wild at zero,
so the zero extension used by $E$ is intermediate. In the
third step the stalk at the interior singularity is the middle
extension stalk of the second step. In particular there is
no deletion of that point in the sum. For generic dual
parameter the rank in each row is the preceding rank plus
the Swan conductor at zero of the inverted input, plus the
tame drop at the interior point for the third step. This
verifies the ranks in the table independently of the count
of slopes at infinity. Simplicity and purity are preserved
at each step. After inversion at the end, the tame dimension
at infinity is $20-2=18$.
\end{proof}

It follows that
\begin{equation}\label{eq:sixopen}
       |T_6(\bfh;\bfk)|\ll\sqrt P
                  \qquad\left(\prod_i h_i k_i\ne0\right).
\end{equation}
Indeed, with opposite vertices $u,v$ and respective
frequencies $c,c'$, the sum is
\[
  \st_v\psi(c'v)\st_u
      \psi(cu)C_{h,k}(u,v)C_{h',k'}(u,v).
\]
For each $v$, the twist by $\psi(cu)$ of the first system
of Lemma~\ref{lem:three} has slope one on at least eighteen
dimensions at infinity. The dual of the second has slope
one on just two. Irreducibility therefore excludes top
compactly supported cohomology in the inner sum. The trace
formula and \cite[Theorem 3.3.1]{Del} bound that sum by
$O(P^{-1/2})$ after the two factors $P^{-1/2}$ from the
paths. Summing over $v$ gives \eqref{eq:sixopen}.

%% file: weights.tex
\section{Inertia invariants and large values}\label{sec:weights}

We extract the information about monodromy contained in
\eqref{eq:face4}, \eqref{eq:secondface} and \eqref{eq:face6}.
For a local system $F$ on a dense open in affine space and a
coordinate hyperplane $D$, write $W_D(F)$ for the invariants
of inertia at its generic point with the residual Galois action.
On a dense open of $D$ this is the restriction of the ordinary
direct image of $F$. For a full support intermediate extension
in ambient dimension $d$, the restriction is generically
$W_D(F)[d]$. This follows also by passing to the generic
transverse trait. Brackets around systems in equalities of
classes denote semisimplification.

\begin{prop}\label{prop:weights}
For the $2r$-cycle, $r=2,3$, the simple perverse sheaf
$\MM_{2r}$ in \eqref{eq:perverse} has full support. Write
$\FF_{2r}$ for its ordinary system on a dense open, pure of
weight zero. On the faces $D=\{h_r=0\}$ we have
\begin{align}
 [\gr_0 W_D(\FF_4)]
    &= [\HH(h_1(k_1+k_2))]+\sum_i [C_{4,i}],\label{eq:w4}\\
 [\gr_0 W_D(\FF_6)]
    &= [\FF_4(h_1,h_2;k_1+k_3,k_2)]+\sum_i [C_{6,i}].
                                                    \label{eq:w6}
\end{align}
Here $\gr_j$ means weight $j$. Each extra geometric term is
independent of at least one of the displayed face coordinates
before combining any of the $k_i$. In particular it is pulled
back on a dense open from the remaining coordinates. In weight
$-1$ the invariants have $\SSS_{2r-1}(1/2)$ as a subquotient.
The statements hold also with cyclically permuted indices.
Finally, $W_{\{k=0\}}(\SSS_3(h,k,l))$ has a subquotient
$\Klo_4(hl)(1)$ of weight $-2$.
\end{prop}

\begin{proof}
All equalities of traces on a face are over all finite
extensions. On any common open of lissity they give equalities
of virtual classes by Chebotarev and semisimplification.
Thus one can take the terms of a specified weight, including
their signs. This can also be seen first at each closed point
using the traces of all powers of Frobenius.

\subsect{Full support}
For the four-cycle, the weight zero part of \eqref{eq:face4}
on the generic face is the positive nonzero class of
$\HH(h_1(k_1+k_2))$. For the six-cycle, once the assertion on
support is known for the four-cycle, the corresponding part
of \eqref{eq:face6} is the positive class of
$\FF_4(h_1,h_2;k_1+k_3,k_2)$. In both cases the calculation
for the path in the preceding sections places its contribution
in lower weights. The linear map to the four frequencies
in \eqref{eq:face6} is surjective, so it meets the generic
open for the four-cycle.

A full support constituent of weight below $d=2r$ contributes
to the face in degree $-d$ and hence only in negative weights.
A constituent of proper support contributes generically on
$D$ only if supported on $D$ itself. Its sign is then negative,
from degree $-(d-1)$. Thus the positive class in weight zero
is impossible unless $\MM_d$ has full support. This proves
the two assertions successively.

\subsect{Other terms of weight zero}
Moving the negative terms to the other side yields
\eqref{eq:w4} and \eqref{eq:w6}. Each extra term comes from
a constituent supported on $D$. Its inverse Fourier transform
is constant along $x_r$ up to shift and twist, and supported
on the boundary of the original torus. By irreducibility its
support lies in a coordinate hyperplane other than $x_r=0$.
Transforming back proves the claimed independence. Here one
uses the elementary Fourier rules exchanging support on a
coordinate hyperplane with pullback in the dual coordinate.
They follow by doing the transform in that coordinate alone.

\subsect{Lower weights}
Multiply the trace of the complex by $(-1)^d$ when reading
a calculation in $d$ variables, so that full support terms
always have positive sign. For $d=4,6$ the term with
$\SSS_{d-1}(1/2)$ in weight $-1$ has positive sign. In
\eqref{eq:face6} any contribution of weight $-1$ from the
four-cycle has positive sign as well, since generically it
comes from degree $-4$. In dimension three the calculation
\eqref{eq:secondface} gives the positive class of
$\Klo_4(hl)(1)$ with this sign convention. In each case
the indicated system on $D$ has inverse Fourier transform
of full support in $d-1$ variables, by
Sections~\ref{sec:faces} and \ref{sec:paths}.

Constituents supported on the face have the opposite sign.
It remains to exclude the indicated system from the contribution
of any \emph{other} full support constituent. Its inverse
Fourier transform is supported on the boundary. If the support
is in a coordinate hyperplane other than the one dual to $D$,
the contribution is independent of one of the coordinates on
$D$. Indeed the ordinary direct image defining the
invariants commutes with the smooth projection forgetting
the unused coordinate, by smooth base change. Constituents
remain pullbacks since the corresponding extension of
function fields is purely transcendental. In particular their inverse
transforms in $d-1$ variables have proper support.

In the remaining case the inverse transform is supported on
the hyperplane dual to $D$, and has proper support within
that hyperplane. To see the latter assertion, at the generic
point of $x_r=0$ the two adjacent Kloosterman factors have
wild characters on the double cover with coefficients
\[
             \pm 2/\sqrt{y_r}\ \pm 2/\sqrt{y_1},
\]
all nonzero there. In the three-variable path the removed
vertex $y$ has only one edge, also totally wild at $y=0$.
Thus both invariants and coinvariants vanish at the generic
point in question. The extension by zero agrees there with
the intermediate extension, as is seen on the generic
transverse trait. There is no boundary constituent supported
on this whole hyperplane. Transforming back now gives a system
independent of the frequency normal to $D$ whose restriction
has inverse transform of proper support in $d-1$ variables.
This again excludes the specified system. All three lower
weight assertions follow.
\end{proof}

\subsect{Proof of the absolute bounds in Proposition~\ref{prop:finite}}
In dimension $d=2r$, outside a closed set of codimension at
least $i+1$, a perverse sheaf has ordinary cohomology only
in degrees at most $-d+i$. For a full support simple
perverse sheaf the strict support condition improves this
to $-d+i-1$ for $i\ge1$. Apply the first bound to the
constituents of weights at most $d-1$ and the second to
$\MM_d$. Stalk weights thus give $O(P^{(i-1)/2})$ for $i=1,2$,
off closed sets of bounded degree by Section~\ref{sec:fourier}.
This suffices for $T_4$ and gives the first assertion for $T_6$.
For the second assertion for $T_6$, \eqref{eq:sixopen} treats
the complement of the coordinate hyperplanes. On any such
hyperplane use \eqref{eq:face6} or its relabelling. The path
costs $O(1)$ and the exceptional set for the four-cycle has
codimension at least three \emph{in that hyperplane}, since
the substitution is surjective linear. This gives codimension
at least four in the full space. The bound $P$ everywhere
follows from contraction.

\subsect{Restriction to curves and planes}
We spell out how we use these generic statements on smaller
spaces. For an inclusion of a smooth section meeting the
open of lissity densely, the natural map from the ordinary
direct image restricted to the section to the ordinary
direct image on the section is injective at a boundary point.
Indeed the dense open in the strict local neighbourhood of
a smooth ambient point is connected. A section of a local
system on it is determined by its value at a single geometric
point there, which may be taken on the section. The argument
applies also at generic points, and preserves residual actions.
Thus subquotients of $W_D$ persist as subquotients of the
invariants on a section at a general point of $D$.

Here a general point is a point in the dense open of the
face on which the stated filtrations are by local systems.
At a closed point of this good open, the presence of a negative
weight in the invariants of a pure weight zero system forces
nontrivial unipotent inertia on any such transverse curve, by
\cite[Theorem 1.8.4]{Del} as in Lemma~\ref{lem:fourface}.
This applies in particular to
\begin{equation}\label{eq:constant}
                  z\longmapsto\SSS_3(a,z,u-z)
\end{equation}
at $z=0$, for $(a,u)$ on a dense open. A nontrivial unipotent
element persists up to a power on pullback to any dominant
curve. The separable part of the extension gives inertia of
finite index at a point above the puncture, and the purely
inseparable part does not change the étale groups.

For another use of unipotent inertia on a boundary see
Ebadi \cite[Proposition 10.19 and Theorem 10.22]{Eb} for
sums of inverses with a linear constraint. There the rank
of $u-1$ for a unipotent element $u$ is compared with the
dimension of a lower weight part. Here the signs on a face
locate a particular negative weight subquotient inside
the invariants of the pure system. We will also use its
dependence on the remaining variables.

%% file: planes.tex
\section{Irreducibility on the moving coordinates}\label{sec:planes}

The translations act on $r-1$ of the $2r$ coordinates.
Irreducibility in all $2r$ variables by itself gives no
such assertion on the translated space. We first keep
$\bfk$ fixed, then take a hyperplane section in $\bfh$.
The key to the first step is the multiplicity of the first
term of \eqref{eq:w4} or \eqref{eq:w6}.

\begin{lem}\label{lem:fibre}
At geometric generic $\bfk$ the system $\FF_{2r}$ in $\bfh$
is geometrically irreducible.
\end{lem}

\begin{proof}
We first justify the multiplicity criterion. Work on an
open where the system $F=\FF_{2r}$ is lisse and let $\pi$
be the projection to $\bfk$. The image of the geometric
generic fibre group is normal in the total geometric image.
Indeed over algebraically closed constants one has the
fundamental group exact sequence over the function field
of the base. The fundamental group of the generic fibre
over that field surjects onto that of the total space, since
a connected finite étale cover of the normal total space
is integral and stays integral at the generic point of
the base. The Zariski closure of the geometric generic fibre
image is therefore reductive. Its unipotent radical would
be normal in the reductive total group. In particular
restriction to that fibre is semisimple. This argument also
applies to any geometrically semisimple total system.

On a smaller base the algebra
$\AAa=R^0\pi_*\End(F)$ is lisse, with generic fibre the
algebra of endomorphisms on the geometric generic fibre.
Evaluation embeds $\pi^*\AAa$ in $\End(F)$, since it is
injective generically. Thus $\AAa$ is pure of weight zero,
taking the base so all fibres are nonempty. The action extends
to the ordinary direct image on the face $D=\{h_r=0\}$
by the projection formula. It acts on $\gr_0 W_D(F)$ by
functoriality of the weight filtration. Suppose this last
system has, on the geometric generic fibre of $D$ over $\bfk$,
an irreducible constituent $J$ of multiplicity one, obtained
by restriction of a system on the whole generic face. Then
\[
           \Hom(J,\gr_0 W_D(F))
\]
on that fibre is a line. Indeed the restriction is semisimple
by purity on the face and the preceding normality argument.
The algebra of the fibre acts unitally on this line. The kernel
is a two-sided ideal stable under the Galois action of the base
function field over algebraically closed constants, since
$J$ and the action are defined over that field. In the
semisimple endomorphism algebra a nonzero such ideal would
give a nontrivial invariant central idempotent. This would
be a geometric projector on the total system, by the same
exact sequence. Total irreducibility excludes it. The algebra
therefore embeds in the endomorphisms of a line, which proves
the criterion.

For $r=2$, take $J=\HH((k_1+k_2)h_1)$ from \eqref{eq:w4}.
It is irreducible on the geometric generic line. A term
independent of $h_1$ is constant there. If a $k_i$ is missing
instead, vary it by automorphisms over the algebraic closure
of the constants and the other parameter. The finite list
of constituents of the extra term is preserved, whereas
the isomorphism class of $J$ has infinite orbit by
\eqref{eq:scale}. Thus the multiplicity is one.

For $r=3$ take $J=\FF_4(h_1,h_2;k_1+k_3,k_2)$ from
\eqref{eq:w6}. This is irreducible in $(h_1,h_2)$ by the
case just proved, using the dominance of the substitution.
Its generic invariants along $h_2=0$ contain as subquotient
\[
                    \HH((k_1+k_2+k_3)h_1).
\]
Here we use the injection at the end of Section~\ref{sec:weights}
for restriction to geometric generic parameters. A constituent
independent of $h_1$ would have constant invariants in $h_1$,
which excludes it. Interchanging $h_1,h_2$ excludes a term
missing $h_2$. Finally if a $k_i$ is missing, a finite
list of systems in $(h_1,h_2)$ yields only finitely many
constituents in the indicated invariants. Varying that $k_i$
would give infinitely many by \eqref{eq:scale}. This proves
multiplicity one again and finishes the proof.
\end{proof}

\subsect{A generic affine hyperplane}
For $r=2,3$ let $U$ be a dense open in $\Aaff^r$ over an
algebraically closed field. The geometric generic hyperplane
$\bfa\cdot\bfh=1$ intersected with $U$ surjects on the
étale fundamental group of $U$. Here is an incidence proof
which does not impose tameness at the boundary. For any
connected finite étale cover $Y\to U$, the incidence of
$y\in Y$ and $\bfa$ with $\bfa\cdot\bfh(y)=1$ is irreducible
of dimension $2r-1$, being an affine bundle over the part
above $\bfh\ne0$. It dominates the parameter space, with
smooth generic fibre of dimension $r-1$.

In the square of the incidence over parameter space the
pairs with linearly independent images in $\Aaff^r$ give
an affine bundle of dimension $r-2$ over an open in $Y^2$.
This part is irreducible of dimension $3r-2$. For dependent
images the two equations force the images to be equal, giving
dimension at most $2r-1$ by finiteness. All components of
the generic square have dimension $2r-2$ over the function
field, so the generic square is irreducible. If the geometric
generic fibre were disconnected, pairs in the same component
and pairs in different components would give two disjoint
nonempty open and closed parts of the square descending to
that field. This contradiction proves the assertion.

\begin{cor}\label{cor:planes}
For $\bfa$ in a dense open, and then $\bfk$ in a dense open
depending on $\bfa$, the system on
\[
        L_{\bfa}=\{\bfh:\bfa\cdot\bfh=1\}
\]
is geometrically irreducible on its open of lissity. All
excluded sets have bounded degree. We can require all
$\alpha_i\ne0$, $\bfk\ne0$, and the following two properties.
\begin{enumerate}
\item On a transverse line in $L_{\bfa}$ through a general
point of each $h_i=0$, local inertia has a nontrivial
unipotent element.
\item On the flag $h_r=0,\ldots,h_2=0$, successive passage
to inertia invariants and subquotients gives, up to constant
twists, both systems
\begin{equation}\label{eq:flag}
    \HH\left(\frac{\sum_i k_i}{\alpha_1}\right),\qquad
    \SSS_3\left(\frac1{\alpha_1}, k_2,\sum_{i\ne2}k_i\right).
\end{equation}
This holds in families over the allowed parameter open,
also for the cyclic permutations. The pair
$(1/\alpha_1,\sum_i k_i)$ belongs to the good open of
\eqref{eq:constant}, and likewise after permutation.
\end{enumerate}
\end{cor}

\begin{proof}
Lemma~\ref{lem:fibre} and the preceding incidence proof give
irreducibility for geometric generic parameters. In the open
where the restriction is lisse take the compactly supported
direct image in degree $2(r-1)$ of its endomorphisms under
projection to the parameters. This has generic rank one by
duality. By Section~\ref{sec:fourier}, outside a proper closed
set of bounded degree its rank remains one, and formation of
this direct image commutes with the fibres. On every such
geometric fibre semisimplicity follows from purity at closed
parameters. For a geometric generic point of a subvariety
it follows from purity on the smooth part of the corresponding
family and the normality argument in Lemma~\ref{lem:fibre}.
Hence the rank proves irreducibility throughout this open.

For the first property use the weight $-1$ subquotient of
Proposition~\ref{prop:weights} and the injection into the
invariants on a transverse curve. For the second, when $r=3$
first take the subquotient $\FF_4$ of \eqref{eq:w6} on
$h_3=0$. Now take its invariants on $h_2=0$. When $r=2$
start directly at this last step. Formula \eqref{eq:w4}
and the term of weight $-1$ give \eqref{eq:flag}.
The symmetry in the last two arguments of $\SSS_3$ follows
by exchanging the two endpoints of the path in
\eqref{eq:face4}.
In particular we take a subquotient \emph{before} passing
to the next invariants. We have used no exactness of the
invariants functor.

For uniformity, impose the opens for the face calculations
at the generic point of each section of a face, including
the last vertex. These conditions are possible by dominance
before the parameters are fixed. On the first face for $r=3$
the section is a variable affine line, and at its last vertex
$h_1=1/\alpha_1$ varies freely. The maps of the $k_i$ in
\eqref{eq:w6} and \eqref{eq:flag} to the two new parameters
are surjective linear. For a line, failure to meet a prescribed
principal open is the identical vanishing of a polynomial on
the line. Equating coefficients after substitution gives
bounded degrees. One uses the same procedure to impose
the open first on $\bfa$, then on $\bfk$. The injections
of Section~\ref{sec:weights} are maps on the corresponding
families. Take each required subquotient on its face before
restricting the parameters to a curve in the allowed open.
Pullback of local systems is exact, and the injection into
the new invariants allows the latter to be larger.
\end{proof}

%% file: groups.tex
\section{Counting tuples by the adjoint representations}\label{sec:groups}

A correlation involves several systems that are irreducible
by Corollary~\ref{cor:planes}. We do not know that the connected
part of each group is simple. If the different simple factors
detect different parameters, requiring just one match for
each position would lose too much. We will count all the
matches together.

\begin{lem}\label{lem:count}
Let $(V_x)_{x\in X}$ be a finite family of irreducible
representations of a group $\Gamma$ over an algebraically
closed field of characteristic zero, of dimensions at most $m$.
Let $G_x$ denote the Zariski closure of the image. Put
\[
  \mathfrak l_x=[\Lie G_x,\Lie G_x]
\]
with $\Gamma$ acting by conjugation. Assume $\mathfrak l_x\ne0$
and that the isomorphism class of this $\Gamma$-module determines
$x$ up to at most $C$ choices. For each positive integer $n$,
outside $O_{m,n,C}(|X|^n)$ ordered tuples $(x_1,\ldots,x_{2n})$,
\[
   \left(\chi\otimes\bigotimes_{i=1}^{2n} V_{x_i}\right)_\Gamma=0
\]
for \emph{every} one-dimensional representation $\chi$. Here
the subscript denotes coinvariants.
\end{lem}

\begin{proof}
All groups are reductive, possibly disconnected, since the
defining representations are faithful semisimple representations
of the image closures. The simple ideals of $\mathfrak l_x$
are irreducible and pairwise inequivalent under the identity
component, as their kernels differ. The sums over the orbits
of these ideals under $G_x$ are therefore the distinct
irreducible $\Gamma$-constituents of $\mathfrak l_x$. We use
their isomorphism classes as the entries of a list for $x$.

Take the joint image closure on the direct sum of all the
positions in the tuple and of $\chi$. Its derived Lie algebra
maps onto each $\mathfrak l_{x_i}$. Each simple ideal in a
target receives an isomorphism from a unique simple ideal
of the source, with the others mapping to zero. This
correspondence respects conjugation by $\Gamma$. A source
orbit seen in two positions thus gives the same entry in
both lists. This is the Lie algebra form of the Goursat
argument, compare \cite[Corollary 3.5]{FKMS}.

If an entry occurs in just one list, the corresponding sum
of source ideals acts trivially in every other position and
on $\chi$. In that one position the span of its action is
nonzero and stable under $\Gamma$, so is the entire space.
Its action thus spans the full tensor product. An invariant
linear form would be invariant under the joint closure,
hence would annihilate that span. Consequently every entry
must occur at least twice for the displayed coinvariants to
be nonzero. The condition is independent of $\chi$.

Order all possible entries and put each list in increasing
order. Fix the list lengths and the equality pattern of the
entries in the $2n$ rows. There are boundedly many patterns.
For each equality class retain its occurrence in just two
distinct rows. Assign a variable to each class, now incident
to just those two rows. In row $i$ let $f_i$ be the indicator
of the projection of the possible lists to the retained
positions. Its support has size at most $|X|$. Summing over
assignments gives an upper bound for the number of tables,
\begin{equation}\label{eq:finner}
             \sum_{\text{assignments}}\prod_i f_i
                  \ \le\ \prod_i\left(\sum f_i^2\right)^{1/2}
                  \ \le\ |X|^n.
\end{equation}
The first inequality is a case of Finner's inequality
\cite{Finner}. Indeed summing one variable by Cauchy--Schwarz
replaces the two incident functions by their partial
$\ell^2$ norms. Continue until no variable remains. Empty
rows have just one possible projection. Retaining two
occurrences of each class suffices to reconstruct every
entry of the original table. Finally each row lifts to at
most $C$ choices of $x_i$.
\end{proof}

For the application we must show that matching the \emph{whole}
adjoint module determines the parameters up to bounded
multiplicity. We give the specialization argument first, as
it applies to any family with irreducible fibres.

%% file: tensors.tex
\section{A finite test for the derived Lie algebra}\label{sec:tensors}

The action in Lemma~\ref{lem:count} is defined using the
group of each individual fibre. To bound the number of
parameters giving a fixed action we have to compare these
groups with that of the whole family. It suffices to keep
track of a bounded collection of tensor invariants. Denote
the derived Lie algebra of a group $G$ by $\mathfrak l(G)$.

\begin{lem}\label{lem:test}
There exists $N=N(m)$ with the following property. Let
$H\subset G\subset\GL(V)$ be reductive algebraic groups
over an algebraically closed field of characteristic zero,
$\dim V=m$. If
\[
  \big((\End V)^{\otimes b}\big)^H
        =\big((\End V)^{\otimes b}\big)^G
               \qquad(1\le b\le N),
\]
then $\mathfrak l(H)=\mathfrak l(G)$.
\end{lem}

\begin{proof}
By reductivity take an $H$-equivariant projector of $\End V$
onto $\Lie H$. Via the trace pairing the case $b=2$ makes
it $G$-equivariant. Thus $\Lie H$ is an ideal of $\Lie G$
and $\mathfrak l(H)$ is a sum of simple ideals. The sum
$\mathfrak c$ of the omitted ideals is stable under $H$,
being the centralizer of $\mathfrak l(H)$ in $\mathfrak l(G)$.
The image of $H$ on it is finite since $\Lie H$ acts trivially.

Suppose $\mathfrak c\ne0$. By Jordan's theorem for finite
linear groups \cite[Theorem 1.1]{Jordan}, this image has an abelian
subgroup of index at most $J$, where $J$ depends only on
$m^2\ge\dim\mathfrak c$. We can pass to complex coefficients
by embedding a field of definition of the finite group in
$\CCo$. The subgroup fixes a rank one projector on
$\mathfrak c$ by simultaneous diagonalization. Extend it
by zero on an $H$-stable complement in $\End V$. Multiply
the elements of the $H$-orbit of this projector in the
symmetric algebra on $\End(\End V)$. There are at most $J$
elements, and the product is nonzero and $H$-invariant.
It is therefore $G$-invariant for $N=\max(2,2J)$, by
symmetrization and the trace pairing. Unique factorization
implies that the connected group $G^\circ$ preserves
each line of factors. The image of the projector is now a
line in $\mathfrak c$ stable by $\mathfrak l(G)$, impossible
for a sum of nonabelian simple ideals in the adjoint
representation.
\end{proof}

\begin{lem}\label{lem:family}
Let $S$ be smooth geometrically irreducible over a finite
field and $U\subset S\times\Aaff^u$ open with nonempty
fibres. On $U$ take a finite direct sum $V$ of local systems,
each irreducible on all geometric fibres, including the
geometric generic fibre. Let $K,G,H_s$ be the geometric
image closures on the total space, the geometric generic
fibre and the fibre at $s$, respectively. Under bounded
complexity of all these input data, outside a proper closed
set in $S$ of bounded degree,
\begin{equation}\label{eq:sameLie}
               \mathfrak l(H_s)=\mathfrak l(G)=\mathfrak l(K)
\end{equation}
after identification by paths. The bound depends only on
the given complexity bounds, including the ranks and
embedding dimensions.
\end{lem}

\begin{proof}
We work over algebraically closed constants. The groups are
reductive by semisimplicity, and $G$ is normal in $K$ by
the generic point argument of Lemma~\ref{lem:fibre}.
If any simple ideals of $\mathfrak l(K)$ were missing from
$\mathfrak l(G)$, their sum would be $G$-stable and would
map injectively to $\Lie K/\Lie G$. The conjugation action
of $G$ on the quotient is trivial by normality. But within
the block diagonal endomorphisms the centralizer of $G$
consists of block scalars, by irreducibility on the generic
fibre of each summand. It cannot contain a nonzero simple
ideal. This proves the second equality.

We explain why $H_s\subset G$ for these open subsets of a
product. In the total geometric fundamental group take the
closed normal image of the geometric generic fibre group.
Any finite quotient killing it gives a finite local system
which on the generic fibre comes from the function field
of $S$. At $s$ choose a constant point of the affine space
giving a section into $U$ on a neighbourhood of $s$. Such
points exist by density over the algebraically closed
constants. Pullback to the section extends the function
field system to this neighbourhood. The resulting system
on $U$ over this neighbourhood agrees with the original
finite system. They agree at the generic point and $U$ is
normal. Thus the
fibre at $s$ acts trivially in every such quotient, proving
the inclusion. This argument also applies with $s$ a
geometric point over a nonclosed point.

For $1\le b\le N(\dim V)$ take $T_b=(\End V)^{\otimes b}$
and consider, for the projection $\pi:U\to S$,
\[
               R^{2u}\pi_!(T_b^\vee).
\]
Its stalk dimension equals the dimension of the fibre
invariants by duality and base change. By
Section~\ref{sec:fourier}, all these ranks agree with
their generic values outside a proper closed set of bounded
degree. Since the spaces of $G$-invariants are included in
the spaces of $H_s$-invariants, this gives equality of the
spaces. Apply Lemma~\ref{lem:test}. The common algebra in
\eqref{eq:sameLie} is stable under $K$, so the choice of
paths does not affect the assertion.
\end{proof}

\begin{cor}\label{cor:torus}
In this setting take $V=F_0\oplus F$, where $F_0$ is fixed
on an open of $\Aaff^u$ and $U$ is contained in its pullback
domain. For the geometric group $K$ of this pair write
$\rho_0$ for the projection to the first block. Suppose
that on every irreducible curve of parameters, recomputing
$K$ on the family over a smooth open of that curve, one has
\begin{equation}\label{eq:nontorus}
                   (\ker\rho_0)^\circ\text{ is not a torus}.
\end{equation}
The trivial group counts as a torus. Then the geometric
parameters at which the two derived Lie algebras of the
individual blocks are isomorphic as representations of the
fibre group are bounded in number, in terms of the complexity
bounds.
\end{cor}

\begin{proof}
At such a parameter the isomorphism is equivariant for
$H_s$ by density. Its first projection kernel acts trivially
on the derived Lie algebra of the second block. Thus the
kernel of the differential of $\rho_0$ meets
$\mathfrak l(H_s)$ in zero. Indeed any element of the
intersection is zero in the first block and central in the
semisimple Lie algebra of the second. Outside the exceptional
set of Lemma~\ref{lem:family} the same holds for
$\mathfrak l(K)$. Normality and reductivity then make the
connected kernel a torus.

This last conclusion cannot hold over any positive
dimensional irreducible subvariety of $S$. Restricting the
family to a curve in its smooth locus would give a subgroup
of the total group, with connected kernel contained in the
torus, contrary to \eqref{eq:nontorus}. Consequently the
desired parameters lie in the bounded degree exception of
Lemma~\ref{lem:family}. Repeat on the smooth part of every
positive dimensional component, including the omitted singular
loci in the next exceptional set. All components can be
taken over finite extensions. The degrees and complexities
stay bounded at each step by Section~\ref{sec:fourier} and
Bézout, and dimension strictly decreases. A zero dimensional
set of bounded degree has bounded cardinality.
\end{proof}

%% file: flags.tex
\section{Determining the parameters from a flag}\label{sec:flags}

Fix a direction $\bfa$ of Corollary~\ref{cor:planes}. Use
$\bfv=(h_2,\ldots,h_r)$ as coordinates on $L_{\bfa}$ and write
$\pi_{\bfa}$ for the parametrization in \eqref{eq:plane}.
For $x=(\bfz,\bft)$ with $\bft$ in the good open for $\bfk$
in that corollary, let
\[
           V_x(\bfv)=\FF_{2r}(\pi_{\bfa}(\bfv+\bfz),\bft).
\]
We use the absolute Galois group of the function field of
the $\bfv$-space over algebraically closed constants as a
common group $\Gamma$.

\begin{prop}\label{prop:recover}
The systems $V_x$ satisfy the hypotheses of
Lemma~\ref{lem:count} with uniform constants. In particular
the entire adjoint module $\mathfrak l_x$ determines $x$
up to boundedly many choices.
\end{prop}

\begin{proof}
Irreducibility is Corollary~\ref{cor:planes}. Along every
translated coordinate hyperplane $v_i=-z_i$, inertia on a
general transverse line has a nontrivial unipotent element.
After taking a power it is still nontrivial and belongs to
the identity component. Its action on the derived Lie algebra
is nontrivial since the kernel in a connected reductive group
of this adjoint action is the centre, a group of semisimple
elements. Thus the module is nonzero and cannot extend as a
lisse system through a general point of any of these hyperplanes.
For a fixed isomorphism class choose one representative. All
the hyperplanes for any other representative belong to the
complement of its lissity open, which has bounded degree.
Indeed one can compare on a transverse line meeting the common
open densely. This bounds the number of translations $\bfz$.

Fix one such translation, undo it and choose a reference
system $F_0$ giving the required module for that translation.
The other system $F$ has variable $\bft$ on the same
hyperplane. We apply Corollary~\ref{cor:torus} on the common
lissity open. All fibre irreducibilities, including on the
geometric generic fibres after restriction of the base, were
established in Corollary~\ref{cor:planes}. We check
\eqref{eq:nontorus}.

\subsect{Keeping the plane fixed}
Take a smooth open of any irreducible curve $C$ of allowed
$\bft$, over $k=\overline{\F}_p$. The total representation
can be read over $k(C)(h_2,\ldots,h_r)$. Take the successive
coordinate valuations
\[
                 h_r=0,\ \ldots,\ h_2=0
\]
on the hyperplane. This is a flag of length one or two.
The decomposition group of a prolongation of the composed
valuation acts on the two subquotients \eqref{eq:flag}, now
with the $t_i$ in place of the $k_i$, by its residual action
over $k(C)$. To make this explicit for $r=3$, its image
for the first valuation acts on the inertia invariants
and hence on the four-cycle subquotient there. The image
on the residue field lies in the decomposition group of
the second valuation. Taking its inertia invariants in
that four-cycle, then taking the two specified subquotients,
gives the claimed representations. This uses the order of
operations in Corollary~\ref{cor:planes}.

We need this residual action even after killing the fixed
representation. Put $L=\overline{k(h_2,\ldots,h_r)}$,
with an extension of the flag valuation. Its final residue
field is $k$. On $L(C)$ use the extension with residue
field $k(C)$. Concretely, for a sum $\sum a_i b_i$ with
$a_i\in L$ and $b_i\in k(C)$ linearly independent over $k$,
take the minimum of the valuations of the $a_i$. This is
independent of the choice of basis. After division by a
coefficient of minimum value the reduction is nonzero,
so the rule is multiplicative and extends to fractions.
It restricts to the original flag valuation on
$k(C)(h_2,\ldots,h_r)$.

The decomposition group over $L(C)$ surjects onto the
absolute Galois group of $k(C)$. For clarity one can first
extend the same rule to the composite of $L$ with an
algebraic closure of $k(C)$ using the fraction field of
their tensor product over $k$. The fields are taken with
independent variables over the algebraically closed field
$k$. Every automorphism of the latter closure over $k(C)$
acts trivially on $L$ in this construction and preserves
the rule. Extend the automorphism to the algebraic closure
and compose with an automorphism over the composite field
to preserve the chosen prolongation. The conjugacy needed
here is recalled below. This proves the surjection. This
subgroup of the flag group acts trivially on $F_0$, since
the latter is defined over the fixed plane.

For the conjugacy, first take a finite Galois extension.
In the integral closure of the base valuation ring, distinct
valuation rings above it have distinct centres. Indeed take
$x$ integral for one valuation and of negative value for
the other. Choose $c\in k^\times$ so that $1+c\sigma x$
does not have positive value for the first valuation for
any Galois element $\sigma$. Only finitely many residues
are excluded. All conjugates of $(1+cx)^{-1}$ are then
integral for the first valuation. The monic polynomial
formed from them has coefficients in the base valuation
ring. Thus this element belongs to the integral closure,
is a unit for the first valuation and has positive value
for the second. The centres are maximal ideals by
integrality. If there were two orbits of centres, the
Chinese remainder theorem would give an integral element
zero modulo one orbit and one modulo the other. Its norm
would have both residues in the base, a contradiction.
Compactness gives conjugacy on the separable closure by
imposing the conditions on all finite Galois extensions.
The purely inseparable prolongation is unique.

\subsect{What varies on the curve}
If the connected kernel of the first projection were a
torus, the Zariski closure of the action of this subgroup
on every subquotient would have a torus as identity component.
This property passes to closed subgroups and images.
If $\sum_i t_i$ varies, the first system of \eqref{eq:flag}
contradicts it by Lemma~\ref{lem:fourface}. Indeed a
nontrivial unipotent at zero persists on the curve under
the nonconstant map. If the sum is constant, some coordinate
varies. Permute the flag cyclically to put this coordinate
in the second position. The second system of \eqref{eq:flag}
is a pullback of \eqref{eq:constant} by that nonconstant
coordinate, and gives the same contradiction. The residual
surjection just proved is used in both cases. This proves
\eqref{eq:nontorus}. Corollary~\ref{cor:torus} now bounds
the choices of $\bft$ and proves the proposition.
\end{proof}

\subsect{Proof of the correlation bound in Proposition~\ref{prop:finite}}
Take the good opens of Corollary~\ref{cor:planes} and restrict
the cycle to a dense open where its top system is lisse and
all other perverse constituents are lisse after shift or zero.
We may require the absolute bound $O(1)$ there. The open
meets the plane densely for generic $\bfa,\bft$ by dominance,
and we impose this condition as in the corollary. On this
open the full trace is that of $V_x$ after translation, up
to $O(P^{-1/2})$ from the lower weights. Use the actual real
trace there and zero elsewhere as in \eqref{eq:localL}.
Complexity remains bounded. A bad $\bft$ gives the identically
zero function under every translation.

Apply Lemma~\ref{lem:count} with the $O(P^D)$ admissible
parameters over the given field. By Proposition~\ref{prop:recover},
outside $O_n(P^{nD})$ tuples the tensor product has no
geometric coinvariants, even after any linear additive twist.
In the sum over $\bfv$ we may work on the common lissity
open. Its complement costs $O_n(P^{u-1})$ even if some
functions have already been extended by zero. The change to
the top traces costs $O_n(P^{u-1/2})$. By duality the top
compactly supported cohomology on this open vanishes.
The trace formula, \cite[Theorem 3.3.1]{Del} and the uniform
Betti bounds of Section~\ref{sec:fourier} give
$O_n(P^{u-1/2})$ as required. All these estimates apply
over every finite extension, with an exceptional set
independent of the twist.

%% file: references.tex
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance in
developing the arguments, writing this manuscript, checking
the references and conducting internal reviews. The
supplementary file \texttt{CycleBounds.lean} checks the
finite counting inequality used in \eqref{eq:finner}, the
balance in \eqref{eq:exchange}, the compensation for the two
modulus reductions and rational inequalities for the
continuous range and the seven parameter choices in
Section~\ref{sec:progressions}.
Numerical tests over small fields and residue rings checked
trace identities and normalizations. These checks do not
establish the geometric arguments, the norm estimates or
the results on progressions. The arguments are proposed
proofs. No part is claimed to have been verified and
understood by a human.